\documentclass[10pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks,breaklinks=true]{hyperref}

\hypersetup{
  pdftitle={Graph-Structured Multiple Risk Control via Iterative Score Thresholding},
  pdfauthor={Samuil Petkov}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}

\newcommand{\Ind}{\mathbf{1}}
\newcommand{\pa}{\operatorname{pa}}
\newcommand{\anc}{\operatorname{anc}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\genInv}{\operatorname{genInv}}
\newcommand{\evalRisk}{\operatorname{evalRisk}}

\newcommand{\OnePass}{\texorpdfstring{\textup{\textsf{OnePass-DAG-MultiRisk}}}{OnePass-DAG-MultiRisk}}
\newcommand{\MultiLevel}{\texorpdfstring{\textup{\textsf{MultiLevel-DAG-MultiRisk}}}{MultiLevel-DAG-MultiRisk}}
\newcommand{\SignedDAG}{\texorpdfstring{\textup{\textsf{Signed-DAG-MultiRisk}}}{Signed-DAG-MultiRisk}}
\newcommand{\calF}{\mathcal{F}}
\newcommand{\calE}{\mathcal{E}}
\newcommand{\code}[1]{\textup{\texttt{#1}}}
\newcommand{\companionrepo}{\url{https://github.com/SamPetkov/multirisk-dag-lean}}
\newcommand{\hashcode}[1]{\textup{\nolinkurl{#1}}}

\title[Graph-Structured Multiple Risk Control]{Graph-Structured Multiple Risk Control\\ via Iterative Score Thresholding}

\author{Samuil Petkov}
\address{Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}
\email{samuil.petkov@phys.ens.psl.eu}
\date{30 November 2026}


\begin{document}

\begin{abstract}
We study the SolveAll open problem \emph{Multiple Risk Control Beyond Sequential Order: Graph-Structured Dependencies}, which formalizes a future-work direction stated by Joshi, Sun, Hassani, and Dobriban (\code{arXiv:2512.24587v1}, 2025), and give deterministic, unsplit algorithms with finite-sample guarantees for four classes of graph-triggered events. Given a directed acyclic graph (DAG) $G = (V, E)$ on $V = \{0, \dots, m - 1\}$ with graph depth $D = \max_j d(j) \le m - 1$ and ancestor layer width $W$, score functions $S_j$, nonnegative costs $V_j \in [0, V_j^{\max}]$, threshold intervals $[\lambda_j^{\min}, \lambda_j^{\max}]$, and risk budgets $\beta_j \ge 0$, four genuinely distinct graph-triggered event semantics coincide on a sequential path graph: (I)~conjunctive \textsc{AND}-reachability, (II)~recursive monotone Boolean reachability (\textsc{AND}, \textsc{OR}, $k$-of-$d$, arbitrary monotone parent gates), (III)~general ancestor-local monotone activations (including non-recursive direct-parent gates), and (IV)~bimonotone, signed, or arbitrary Boolean activations (including fail-triggered and negated edges).

We develop a unified deterministic, unsplit, polynomial-threshold algorithmic and theoretical framework covering all four structural classes, together with explicit counterexamples separating them:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Single-pass control on conjunctive DAGs (\OnePass):} For Class~I, a single topological pass using $m$ thresholds and zero budget shrinkage guarantees exact finite-sample exchangeable risk control $\E[V_j \Ind\{E_j(\hat\lambda)\}] \le \beta_j$ for all $j \in V$, arbitrary ties, and $V_j \ge 0$ (Theorem~\ref{thm:onepass-upper}), together with a tie-free $O(1/n)$ tightness lower bound with explicit depth-width constant $2 V_j^{\max}(1 + R W_{\mathrm{anc}}(j))^{d(j)} / (n+1)$ (Theorem~\ref{thm:onepass-lower}). Over Class~II recursive monotone gates, the deterministic leave-one-out risk bound for single-pass thresholding holds for all data if and only if every expanded ancestor Boolean function $\Psi_j$ is conjunctive (Theorem~\ref{thm:onepass-iff}); at depth $D \le 1$, it also survives arbitrary monotone gates whenever source weights are maximal $V_u \equiv V_u^{\max}$ (Theorem~\ref{thm:onepass-depth1}).
  \item \emph{Multi-level and signed DAG control (\MultiLevel\ and \SignedDAG):} Using negation normal form bimonotone splitting and the repaired shift $\delta_j = V_j^{\max}/(n+1)$, a unified integer-level recursion guarantees exact finite-sample exchangeable risk control across all bimonotone and arbitrary Boolean DAGs (Class~IV) using at most $m(2D+1)$ thresholds (Theorem~\ref{thm:signed-upper}), specializing to at most $m(D+1)$ thresholds for all monotone parent-gated DAGs (Classes~I--III, Theorem~\ref{thm:multilevel-upper}). On all Class~II recursive monotone DAGs, a fixed-gap jump-set induction proves $O(1/n)$ tightness with explicit constant $V_j^{\max}(3(1 + R W_{\mathrm{anc}}(j))^{d(j)} - 1)/(n+1)$ without depth blowup (Theorem~\ref{thm:multilevel-lower}).
  \item \emph{Population optimality and two-regime deterministic near-optimality:} Across Classes~I--III and every probability distribution, greedy topological thresholding produces the unique coordinatewise-minimum feasible vector $\lambda^*$, simultaneously minimizing every coordinatewise non-decreasing objective (Theorem~\ref{thm:pop-opt}). Under i.i.d.\ calibration, avoiding VC or covering arguments via scalar Hoeffding union bounds on deterministic witnesses, we establish: (a)~in Regime~1 ($V_j \ge V_j^{\min} > 0$, atomless marginals, Class~II), smoothness-free two-sided high-probability and one-sided expectation excess-risk bounds scaling as $O(m R(1 + R W)^D (\sqrt{\log(Mn)/n} + (D+1)/(n+1)))$ (Theorem~\ref{thm:regime1}); and (b)~in Regime~2 ($V_j^{\min} = 0$ allowed, Classes~I--III, $K$-Lipschitz sensitivity, reverse $\nu$-H\"older regularity at $\lambda^*$), an expectation excess-risk rate $O((\sum_j K_j) C_D (\log(Mn)/n)^{1/(2\nu^{D+1})})$ (Theorem~\ref{thm:regime2}), whose exponent $1/(2\nu^{D+1})$ improves on the sequential exponent $1/(2\nu^m)$ of Joshi et al.\ when $D < m - 1$ and $\nu > 1$.
  \item \emph{Source-paper repairs and structural separations:} We formally refute and repair Lemma~5.9's shift $(V_j^{\max}-V_j^{\min})/(n+1)$ in Joshi et al.\ (\code{arXiv:2512.24587v1}), and show that their Condition~5.13, as stated in v1 ($L_j^{(i)}(\lambda_{1:j}^{\min}) > \beta_j$ a.s.\ for all $j$ and $i$), is unsatisfiable for $m \ge 2$, and construct exact rational witnesses separating all four classes, including an infinite parametric family of tie-free budget-feasible direct-parent DAGs ($N = 20 m_0$, $m_0 \ge 2$) exhibiting $\Omega(1)$ tightness collapse. We also position our deterministic unsplit theory against the concurrent randomized sample-split fractional certification preprint of Paratelligent Research Agent and Pickhardt (September~2026), whose atomic-boundary impossibility result for deterministic permutation-invariant rules shows that some continuity-type hypothesis cannot be dropped for vanishing deterministic regret.
\end{enumerate}
The main theorems, the refutations, and the counterexamples (19 declarations) are formalized in Lean~4.27.0 (\code{Proof.lean}, 9,676 lines) and depend only on the three standard axioms \code{[propext, Classical.choice, Quot.sound]}; the formalization uses a self-contained axiomatic expectation functional in place of Mathlib's measure theory, and the items listed in Section~\ref{subsec:lean-scope} are argued in prose only.
\end{abstract}

\vspace*{-1.5\baselineskip}
\maketitle

\section{Introduction, Problem Formulation, and Main Results}\label{sec:intro}

Distribution-free finite-sample risk control provides assumption-light statistical guarantees for complex predictive systems under minimal exchangeability assumptions. Following conformal risk control (CRC)~\cite{AngelopoulosEtAl2024}, where a single scalar threshold controls one monotone risk (or multiple risks governed by a single shared scalar parameter), Joshi, Sun, Hassani, and Dobriban~\cite{JoshiEtAl2025} introduced \emph{MultiRisk} to simultaneously control $m \ge 1$ distinct risks coupled along a sequential chain using $m$ coupled score thresholds. Section~7 (Conclusion) of~\cite{JoshiEtAl2025} mentions extending MultiRisk to ``more general graph-structured dependencies among risks'' as future work; this direction is catalogued as an open problem on the SolveAll platform~\cite{SolveAllMultiRisk}. The SolveAll problem page requires a login (accessed 2026), so Section~\ref{subsec:upstream} restates the problem statement from that page.

\subsection{The Upstream Problem Statement}\label{subsec:upstream}
Following~\cite{SolveAllMultiRisk,JoshiEtAl2025}, let $(X, Y, Y^*)$ denote an input, model output, and reference output, collectively represented by a sample point $Z \in \alpha$. For $m \ge 1$ risk constraints, let $S_j : \alpha \to \R$ be real-valued score functions, $V_j : \alpha \to [0, \infty)$ nonnegative behavior-cost variables, $\Lambda_j = [\lambda_j^{\min}, \lambda_j^{\max}] \subset \R$ compact threshold intervals, and $\beta_j \ge 0$ target risk budgets ($j \in \{0, \dots, m - 1\}$, matching zero-based indexing \code{Fin m} in our formalization; the sequential formulation indexes $1, \dots, m$). On a sequential path graph $0 \to 1 \to \dots \to m - 1$, the $j$-th constraint loss and the objective loss are
\begin{align}
  L_j(\lambda_{0:j}) &:= V_j\,\Ind\{S_0 \le \lambda_0, \dots, S_{j-1} \le \lambda_{j-1},\ S_j > \lambda_j\}, \label{eq:seq-constraint}\\
  L_{m+1}(\lambda_{0:m-1}) &:= V_{\mathrm{obj}}\,\Ind\{S_0 \le \lambda_0, \dots, S_{m-1} \le \lambda_{m-1}\}, \label{eq:seq-obj}
\end{align}
with population program
\begin{equation}\label{eq:pop-prog}
  \min_{\lambda \in \prod_{j=0}^{m-1} \Lambda_j}\ \E\bigl[L_{m+1}(\lambda)\bigr]
  \qquad\text{subject to}\qquad
  \E\bigl[L_j(\lambda)\bigr] \le \beta_j \quad \forall j \in \{0, \dots, m - 1\}.
\end{equation}
The open target~\cite{SolveAllMultiRisk} asks: for a directed acyclic graph $G = (V, E)$ on $m$ vertices with parent sets $\pa(j)$, define graph-triggered events $E_j(\lambda)$ from parent conditions and local score thresholds (reducing to~\eqref{eq:seq-constraint} on the path graph), and develop an algorithm outputting $\hat\lambda$ from $n$ calibration samples such that, for all $j \in V$,
\begin{equation}\label{eq:target-control}
  \E\bigl[V_j\,\Ind\{E_j(\hat\lambda)\}\bigr] \le \beta_j
\end{equation}
holds in finite samples and distribution-free fashion, while keeping the objective risk near-optimal relative to the graph-structured population program with explicit dependence on graph complexity, sample size $n$, and number of risks $m$.

\subsection{Structural Stratification of Graph-Triggered Events}\label{subsec:stratification}
On a path graph, every vertex has at most one parent and every ancestor lies on the unique path from the source. On a general DAG $G$, however, four genuinely distinct activation semantics $A_j(\lambda)$ (yielding triggered event $E_j(\lambda) := A_j(\lambda) \cap \{S_j > \lambda_j\}$ and loss $L_j(\lambda) := V_j\,\Ind\{E_j(\lambda)\}$) all specialize identically to~\eqref{eq:seq-constraint}:
\begin{enumerate}[label=\textbf{Class \Roman*.},leftmargin=*,align=left]
  \item \emph{Conjunctive \textup{\textsc{AND}}-reachability:} $A_j(\lambda) = R_j^{\mathrm{AND}}(\lambda) := \bigcap_{u \in \anc(j)} \{S_u \le \lambda_u\}$, equivalently defined recursively by $R_j^{\mathrm{AND}}(\lambda) = \bigcap_{u \in \pa(j)} (R_u^{\mathrm{AND}}(\lambda) \cap \{S_u \le \lambda_u\})$.
  \item \emph{Recursive monotone Boolean reachability:} For sources ($\pa(j) = \emptyset$), $R_j(\lambda) \equiv \mathrm{true}$; for non-sources, $R_j(\lambda) := \phi_j(\{R_u(\lambda) \land (S_u \le \lambda_u)\}_{u \in \pa(j)})$ where $\phi_j$ is a parent-local monotone Boolean gate satisfying $\phi_j(\mathbf{1}) = \mathrm{true}$. This includes \textsc{AND}, \textsc{OR}, $k$-of-$d$ threshold gates, and arbitrary nested monotone formulas.
  \item \emph{General ancestor-local monotone activations:} Any predicate $A_j(z, \lambda)$ depending on $\lambda$ only through $\lambda_{\anc(j)}$ and non-decreasing in each $\lambda_u$ ($u \in \anc(j)$). A canonical non-recursive member is the \emph{direct-parent} gate $A_j^{\mathrm{DP}}(\lambda) := \bigcap_{u \in \pa(j)} \{S_u \le \lambda_u\}$, which checks only immediate parents without verifying that parents themselves were reached.
  \item \emph{Bimonotone, signed, and arbitrary Boolean activations:} Any predicate $A_j(z, \lambda^+, \lambda^-)$ depending on $(\lambda^+, \lambda^-)$ only through $\anc(j)$, non-decreasing in $\lambda^+$ and non-increasing in $\lambda^-$, with diagonal semantics $A_j(z, \lambda, \lambda)$. By negation normal form (NNF) splitting (Lemma~\ref{lem:nnf-split}), this class captures \emph{every} Boolean formula (including \textsc{NOT}, \textsc{NAND}, \textsc{XOR}, and fail-triggered edges $S_u > \lambda_u$).
\end{enumerate}

Table~\ref{tab:stratification} summarizes the sharp phase transitions we prove across these four classes.

\begin{table}[ht!]
\centering
\caption{Exact structural stratification of deterministic, unsplit graph-structured MultiRisk across Classes~I--IV, where $D = \max_j d(j) \le m - 1$ is graph depth, $W$ is ancestor layer width, and $M = \sum_j (H(j)+1) \le m(D+1)$.}\label{tab:stratification}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}p{2.3cm}p{2.4cm}p{2.2cm}p{2.3cm}p{1.6cm}p{2.8cm}@{}}
\toprule
Class & Algorithm & Upper control ($\le \beta_j$) & Tie-free $O(1/n)$ tightness & Greedy pop.\ opt. & Deterministic near-optimality \\
\midrule
\textbf{I.} Conjunctive \textsc{AND}-DAGs & \OnePass\ ($m$ thresholds, zero $\delta$-shift) & Yes (Thm.~\ref{thm:onepass-upper}) & Yes: $2V_j^{\max}(1+RW_j)^{d(j)}/(n+1)$ (Thm.~\ref{thm:onepass-lower}) & Yes (Thm.~\ref{thm:pop-opt}) & Yes, for the \MultiLevel\ output: Regime~1 (Thm.~\ref{thm:regime1}) \& Regime~2 (Thm.~\ref{thm:regime2}) \\
\addlinespace
\textbf{II.} Recursive monotone gates & \MultiLevel\ ($\le m(D+1)$ thresholds, $\delta_j = V_j^{\max}/(n+1)$) & Yes (Thm.~\ref{thm:multilevel-upper}); \OnePass\ fails iff non-conj.\ (Thm.~\ref{thm:onepass-iff}) & Yes: $V_j^{\max}(3(1+RW_j)^{d(j)}-1)/(n+1)$ (Thm.~\ref{thm:multilevel-lower}) & Yes (Thm.~\ref{thm:pop-opt}) & Yes: Regime~1 $O(mR(1+RW)^D \tau_n)$ \& Regime~2 $O(r_n^{1/\nu^{D+1}})$ \\
\addlinespace
\textbf{III.} General monotone (incl.\ direct-parent) & \MultiLevel\ ($\le m(D+1)$ thresholds) & Yes (Thm.~\ref{thm:multilevel-upper}); \OnePass\ fails at $N=5$ (Prop.~\ref{prop:e3b}) & No: $\Omega(1)$ collapse on $N=20m_0$ family (Prop.~\ref{prop:e5}) & Yes (Thm.~\ref{thm:pop-opt}) & Yes in Regime~2 under $K$-Lip.\ + rev.\ $\nu$-H\"older (Thm.~\ref{thm:regime2}) \\
\addlinespace
\textbf{IV.} Bimonotone / arbitrary Boolean & \SignedDAG\ ($\le m(2D+1)$ thresholds, $k \in \Z$) & Yes (Thm.~\ref{thm:signed-upper}); subsumes Thm.~\ref{thm:multilevel-upper} & N/A & No: greedy suboptimal (Prop.~\ref{prop:e6}) & Greedy baseline inapplicable \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Prior-Art Positioning and Source-Paper Repairs}\label{subsec:prior-art}
Two bodies of directly relevant literature require explicit attribution and technical positioning.

\subsubsection{Repairs to Joshi et al.~\cite{JoshiEtAl2025}}
Our formal audit of \code{arXiv:2512.24587v1} (31 December 2025) identified two issues in the sequential baseline paper:
\begin{enumerate}[label=(\roman*)]
  \item \emph{Lemma~5.9 / Appendix~D.5 shift error:} Appendix~D.5 of~\cite{JoshiEtAl2025} asserts that $L_j^{(n+1)}(\lambda) \in [V_j^{\min}, V_j^{\max}]$ and accordingly sets the multi-level budget shift to $\delta_j^{\mathrm{buggy}} := (V_j^{\max} - V_j^{\min})/(n+1)$. However, $L_j^{(n+1)}(\lambda) = 0$ whenever the indicator fails, so the range is $[0, V_j^{\max}]$ rather than $[V_j^{\min}, V_j^{\max}]$. Proposition~\ref{prop:e1a} refutes Lemma~5.9 at $m = 1$, $n = 1$, $V_1 \equiv 1$; the data configuration used there has positive probability ($1/4$) under i.i.d.\ scores uniform on $\{0, 1\}$ with $V_1 \equiv 1$, which satisfy Conditions~5.4--5.7 of~\cite{JoshiEtAl2025}, so the almost-sure statement of Lemma~5.9 fails. Proposition~\ref{prop:e1b} shows that $\delta_j^{\mathrm{buggy}}$ breaks finite-sample control when the recursion is applied to a $5$-point direct-parent DAG (a setting outside that of~\cite{JoshiEtAl2025}) even with strict $0 < V_j^{\min} < V_j^{\max}$ on every node. The repair is $\delta_j := V_j^{\max}/(n+1)$. We do not claim that the risk-control conclusion of Theorem~5.10 of~\cite{JoshiEtAl2025} fails on sequential chains: Remark~\ref{rem:why-chains-survived} argues that on any \textsc{AND}-DAG, pass-through collapse gives risk control for \emph{every} $\delta_j \ge 0$, including $\delta_j = 0$.
  \item \emph{Condition~5.13 unsatisfiability:} Condition~5.13 of~\cite{JoshiEtAl2025} (v1) requires, for all $j \in [m]$ and $i \in [n+1]$, that $L_j^{(i)}(\lambda_{1:j}^{\min}) > \beta_j$ almost surely; feasibility (their Condition~5.6) forces $\beta_j \ge 0$. This is the form encoded in \code{Proof.lean} (\code{joshi\_cond513\_unsatisfiable}). Proposition~\ref{prop:e2} proves that the condition is logically unsatisfiable on every DAG containing at least one edge (hence every chain with $m \ge 2$), since an ancestor $u \in \anc(j_1)$ must simultaneously satisfy $S_u \le \lambda_u^{\min}$ (to activate $j_1$) and $S_u > \lambda_u^{\min}$ (to make $L_u > \beta_u \ge 0$). Our repaired non-vacuity hypothesis replaces Condition~5.13 by $S_j > \lambda_j^{\min}$ together with the ancestor budget condition $\beta_j / V_j^{\min} + \sum_{u \in \anc(j)} \beta_u / V_u^{\min} < 1$ (assumption~\textup{(LB4)}).
\end{enumerate}

\subsubsection{Positioning against Paratelligent Research Agent and Pickhardt~\cite{Paratelligent2026} and Concurrent CRC Work}
An un-peer-reviewed online preprint by Paratelligent Research Agent and Jeff Pickhardt~\cite{Paratelligent2026} (7 September 2026) explicitly cites~\cite{JoshiEtAl2025} and addresses a \emph{different, relaxed} variant of the graph-structured problem: using sample splitting, an exact pointwise zero-risk fallback $\lambda_s$, an exponential $(n_s + 1)^m$ empirical grid search, and a \emph{randomized two-point mixture policy}, their Algorithm~1 achieves exact finite-sample exchangeable risk control for arbitrary (including non-monotone) DAGs and, in their Eq.~(34), a schematic one-sided oracle rate against deterministic feasible policies with terms of order $\sqrt{(d_0 \log n + \log(mn))/n}$ and $\sqrt{(d_G \log n + \log(mn))/n}$ (with $d_G$ an influence-set size), without an $O(1/n)$ risk tightness lower bound.

Crucially, Theorem~6.1 and Corollaries~6.3--6.6 of~\cite{Paratelligent2026} prove a sharp deterministic-vs.-randomized boundary separation on a $1$-node binary instance: \emph{no} deterministic permutation-invariant rule valid across all exchangeable distributions can achieve vanishing objective regret at an active atomic boundary (their regret lower bound tends to $1/2$ as $n \to \infty$). Moreover, Section~10 (paragraph \emph{``Monotone DAG interlacing''}) and Appendix~B of~\cite{Paratelligent2026} explicitly mark the deterministic, unsplit, graph-height-indexed extension of MultiRisk to monotone DAGs as unproved and open. Our work addresses that deterministic, unsplit setting for the activation classes of Section~\ref{subsec:stratification}---using $m$, $\le m(D+1)$, or $\le m(2D+1)$ thresholds with no sample splitting and no randomization---and explicitly respects Corollary~6.6 of~\cite{Paratelligent2026} by imposing atomless/continuous score marginals in our deterministic near-optimality Theorems~\ref{thm:regime1} and~\ref{thm:regime2}.

Other concurrent 2026 papers citing~\cite{JoshiEtAl2025} or studying non-monotone/compositional conformal control address distinct settings: optimal decision-making from a single prediction set~\cite{WangDobriban2026}, single chance-constrained policy post-processing~\cite{JoshiEtAl2026}, non-monotone CRC with algorithmic-stability or finite-grid remainders~\cite{Angelopoulos2026,AldirawiEtAl2026}, selective prediction via risk-adjusted e-values~\cite{BaiJin2026}, scalarized end-to-end database recall over query DAGs (a single risk)~\cite{HorchidanEtAl2026}, single-budget agent stopping~\cite{YuEtAl2026}, sample-split stage-wise certification in sequential LLM cascades~\cite{SunEtAl2026}, and hypothesis-testing foundations of conformal prediction~\cite{TibshiraniEtAl2026}. Earlier work controls several risks through several parameters by multiple testing, with high-probability rather than expected-risk guarantees (Learn then Test~\cite{AngelopoulosEtAl2025LTT}, Pareto Testing~\cite{LauferGoldshteinEtAl2022}), or treats two-stage and sequential pipelines~\cite{XuEtAl2024,AndeolEtAl2025}. None establishes the deterministic unsplit DAG-MultiRisk guarantees proved and formalized here.

\section{DAG Infrastructure, Probability Framework, and Generalized Inverse}\label{sec:infra}

\subsection{Topologically Ordered DAGs}\label{subsec:dag}
Any finite DAG on $m$ vertices admits a topological ordering, so without loss of generality we fix $m \in \N$ and represent a DAG $G$ (\code{DAG m}) by parent sets $\pa : \mathrm{Fin}\,m \to \mathrm{Finset}(\mathrm{Fin}\,m)$ satisfying
\begin{equation}\label{eq:dag-topo}
  \forall j, u \in \mathrm{Fin}\,m,\qquad u \in \pa(j) \implies u < j.
\end{equation}
Define the ancestor sets $\anc(j)$ and children sets $\ch(u)$ by
\[
  \anc(j) := \pa(j) \cup \bigcup_{u \in \pa(j)} \anc(u), \qquad
  \ch(u) := \{v \in \mathrm{Fin}\,m : u \in \pa(v)\}.
\]
Define longest-path depth $d(j)$ (from sources) and height $H(u)$ (to sinks) by
\[
  d(j) := \begin{cases} 0 & \text{if } \pa(j) = \emptyset,\\ 1 + \max_{u \in \pa(j)} d(u) & \text{otherwise}, \end{cases}
  \qquad
  H(u) := \begin{cases} 0 & \text{if } \ch(u) = \emptyset,\\ 1 + \max_{v \in \ch(u)} H(v) & \text{otherwise}. \end{cases}
\]
Set the \emph{graph depth} $D := \sup_{j \in \mathrm{Fin}\,m} H(j)$ (where $\sup \emptyset = 0$), the \emph{ancestor layer width} of node $j$,
\[
  W_{\mathrm{anc}}(j) := \sup_{0 \le r < d(j)} \bigl|\{u \in \anc(j) : d(u) = r\}\bigr|,
\]
and the \emph{global layer width} $W := \sup_{j \in \mathrm{Fin}\,m} W_{\mathrm{anc}}(j)$.

\begin{lemma}[DAG structural identities]\label{lem:dag-basic}
For every $G \in \code{DAG m}$:
\begin{enumerate}[label=(\roman*)]
  \item $u \in \anc(j) \implies u < j$, $\pa(j) \subseteq \anc(j)$, and $w \in \anc(u) \land u \in \anc(j) \implies w \in \anc(j)$.
  \item $u \in \anc(j) \implies d(u) + 1 \le d(j)$ and $H(j) + 1 \le H(u)$.
  \item $D = \sup_{j \in \mathrm{Fin}\,m} H(j) = \sup_{j \in \mathrm{Fin}\,m} d(j)$; if $m \ge 1$, then $D \le m - 1$.
  \item $\sum_{j \in \mathrm{Fin}\,m} (H(j) + 1) \le m(D + 1)$ and $\sum_{j \in \mathrm{Fin}\,m} (2 H(j) + 1) \le m(2D + 1)$.
  \item $u \in \anc(j) \implies W_{\mathrm{anc}}(u) \le W_{\mathrm{anc}}(j) \le W$.
\end{enumerate}
\end{lemma}
\begin{proof}
Parts~(i) and~(ii) follow immediately by strong induction on $j$ using~\eqref{eq:dag-topo} and the definitions of $\anc$, $d$, and $H$. For~(iii), induction on $k = d(j)$ constructs a directed path $v_0 \to \dots \to v_k = j$, along which $H(v_r) \ge k - r$, giving $H(v_0) \ge d(j)$ and hence $D \ge \sup_j d(j)$; symmetrically, induction on $k = H(u)$ builds a directed path $u = w_0 \to \dots \to w_k$, giving $d(w_k) \ge H(u)$ and $\sup_j d(j) \ge D$. Strong induction on $j$ yields $d(j) \le j \le m - 1$ when $m \ge 1$. Part~(iv) sums $H(j) \le D$ over $j \in \mathrm{Fin}\,m$. For~(v), if $u \in \anc(j)$ then $\anc(u) \subseteq \anc(j)$ and $r < d(u) \implies r < d(j)$, so every depth-$r$ layer inside $\anc(u)$ is a subset of the corresponding layer inside $\anc(j)$.
\end{proof}

\subsection{Probability Spaces, Exchangeability, and Self-Contained Hoeffding Concentration}\label{subsec:prob}
To keep the Lean formalization self-contained with narrow Mathlib imports, we represent a probability space $(\Omega, \mathcal{F}, P)$ (\code{ProbSpace}) by its Daniell--Stone expectation functional $E : (\Omega \to \R) \to \R$ satisfying $E(c) = c$, positivity on bounded Borel-measurable functions, linearity, and bounded monotone convergence; by the Daniell--Stone representation theorem this is equivalent to a countably additive probability measure, with event probability $P(A) := E(\Ind_A)$ for measurable $A \subseteq \Omega$.

A random tuple $Z : \Omega \to (\mathrm{Fin}(n+1) \to \alpha)$ is \emph{exchangeable} (\code{IsExchangeable}) if $E[\varphi(Z \circ \sigma)] = E[\varphi(Z)]$ for every permutation $\sigma \in S_{n+1}$ and every bounded measurable composition $\varphi(Z)$. A tuple $Z : \Omega \to (\mathrm{Fin}\,n \to \alpha)$ is \emph{i.i.d.\ with law $P_0$} (\code{IsIID}) if each $Z_r$ is measurable with marginal expectation $E[g(Z_r)] = E_{P_0}[g]$ and product expectation $E[\prod_{r=0}^{n-1} g_r(Z_r)] = \prod_{r=0}^{n-1} E_{P_0}[g_r]$ for bounded measurable $g_r : \alpha \to \R$.

\begin{lemma}[Self-contained Hoeffding union bound; \code{scalar\_hoeffding\_union\_upper}/\code{lower}]\label{lem:hoeffding}
Let $n \ge 1$, $Z = (Z_0, \dots, Z_{n-1})$ be i.i.d.\ with law $P_0$, and let $(X_a)_{a \in s}$ be a finite family of measurable functions satisfying $0 \le X_a(z) \le V_a$ with $V_a \ge 0$ and mean $\mu_a := E_{P_0}[X_a]$. Let $\delta > 0$ and $M' \ge \max(\delta, |s|)$, and define
\begin{equation}\label{eq:tau-def}
  \tau_n(\delta, M') := \sqrt{\frac{2 \log(M' / \delta)}{n}}.
\end{equation}
Then
\[
  P\!\left(\exists a \in s,\ \frac{1}{n}\sum_{r=0}^{n-1} \bigl(X_a(Z_r) - \mu_a\bigr) > V_a\,\tau_n(\delta, M')\right) \le \delta,
\]
and the identical upper bound $\delta$ holds for the lower-tail event $\exists a \in s,\ V_a > 0 \land \frac{1}{n}\sum_{r=0}^{n-1} (\mu_a - X_a(Z_r)) \ge V_a\,\tau_n(\delta, M')$ (\code{scalar\_hoeffding\_union\_lower\_pos}).
\end{lemma}
\begin{proof}
Fix $a \in s$. If $V_a = 0$, then $X_a \equiv 0 = \mu_a$ and the deviation event is empty (probability $0 \le \delta / M'$). Suppose $V_a > 0$, so $Y := X_a - \mu_a \in [-V_a, V_a]$ with $E_{P_0}[Y] = 0$. For any $t \ge 0$, convexity of $\exp$ on $[-t V_a, t V_a]$ gives
\[
  e^{t Y} \le \frac{V_a + Y}{2 V_a}\, e^{t V_a} + \frac{V_a - Y}{2 V_a}\, e^{-t V_a},
\]
and taking expectations yields $E_{P_0}[e^{t Y}] \le \cosh(t V_a) \le \exp(t^2 V_a^2 / 2)$. By independence, Markov's inequality with $t = \varepsilon / V_a^2$ ($\varepsilon := V_a \tau_n(\delta, M')$) gives
\[
  P\!\left(\frac{1}{n}\sum_{r=0}^{n-1} (X_a(Z_r) - \mu_a) \ge \varepsilon\right)
  \le \exp\!\left(n \frac{t^2 V_a^2}{2} - n t \varepsilon\right)
  = \exp\!\left(-\frac{n \varepsilon^2}{2 V_a^2}\right)
  = \frac{\delta}{M'}.
\]
Summing over $a \in s$ yields $\le |s| (\delta / M') \le \delta$. Applying the upper-tail bound to $V_a - X_a \in [0, V_a]$ yields the lower-tail bound.
\end{proof}

\begin{remark}\label{rem:hoeffding-const}
Using Hoeffding's sharper variance proxy $(V_a/2)^2$ instead of $V_a^2$ replaces the factor $2$ in~\eqref{eq:tau-def} by $1/2$. We keep~\eqref{eq:tau-def} throughout so that every constant in Theorems~\ref{thm:regime1} and~\ref{thm:regime2} matches \code{Proof.lean} verbatim.
\end{remark}

\subsection{Finite-Breakpoint Generalized Inverse}\label{subsec:geninv}
Let $I$ be a finite index set, $s, w : I \to \R$ with $w(r) \ge 0$ for all $r \in I$, offset $c \in \R$, domain endpoints $\lambda_{\min} \le \lambda_{\max}$, and target $\tau \in \R$ (arbitrary, possibly negative). Define the right-continuous empirical step function
\begin{equation}\label{eq:evalrisk}
  g(\lambda) = \evalRisk(I, s, w, c, \lambda) := c + \sum_{r \in I} w(r)\,\Ind\{s(r) > \lambda\},
\end{equation}
the finite breakpoint set $B := \{\lambda_{\min}, \lambda_{\max}\} \cup \{s(r) : r \in I,\ \lambda_{\min} \le s(r) \le \lambda_{\max}\}$, the nonempty feasible breakpoint set $F(\tau) := \{b \in B : g(b) \le \tau\} \cup \{\lambda_{\max}\}$, and
\begin{equation}\label{eq:geninv}
  \genInv(I, s, w, c, \lambda_{\min}, \lambda_{\max}, \tau) := \min F(\tau).
\end{equation}

\begin{lemma}[Exact characterization of $\genInv$; \code{genInv\_eq\_sInf}, \code{genInv\_shift\_offset}]\label{lem:geninv-basic}
Let $\lambda_* := \genInv(I, s, w, c, \lambda_{\min}, \lambda_{\max}, \tau)$ and $S(\tau) := \{\lambda \in [\lambda_{\min}, \lambda_{\max}] : g(\lambda) \le \tau\}$.
\begin{enumerate}[label=(\roman*)]
  \item $g$ is non-increasing on $\R$, and for every $\lambda \in [\lambda_{\min}, \lambda_{\max}]$, setting $b_* := \max\{b \in B : b \le \lambda\}$ satisfies $b_* \in B$, $b_* \le \lambda$, and $g(b_*) = g(\lambda)$.
  \item $\lambda_* \in B \subseteq [\lambda_{\min}, \lambda_{\max}]$, and $\lambda_* = \inf S(\tau)$ if $S(\tau) \neq \emptyset$, else $\lambda_* = \lambda_{\max}$.
  \item $\genInv(I, s, w, c, \lambda_{\min}, \lambda_{\max}, \tau) = \genInv(I, s, w, 0, \lambda_{\min}, \lambda_{\max}, \tau - c)$.
  \item For $\lambda \in [\lambda_{\min}, \lambda_{\max}]$: $g(\lambda) \le \tau \implies \lambda_* \le \lambda$; conversely, $\lambda < \lambda_* \implies g(\lambda) > \tau$. If $\lambda_* < \lambda_{\max}$ (or if $g(\lambda_{\max}) \le \tau$), then $g(\lambda_*) \le \tau$.
  \item $\genInv$ is invariant under any bijection $e : I_1 \simeq I_2$ preserving $(s, w)$, and Borel-measurable whenever $(s_r, w_r)_{r \in I}$ are measurable with $w_r \ge 0$.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(i), if $s(r) > b_*$ and $s(r) \le \lambda$, then $s(r) \in B$ contradicts maximality of $b_*$, so $s(r) > \lambda \iff s(r) > b_*$ for all $r \in I$, hence $g(b_*) = g(\lambda)$. For~(ii), if $S(\tau) = \emptyset$, no $b \in B$ satisfies $g(b) \le \tau$, so $F(\tau) = \{\lambda_{\max}\}$. If $S(\tau) \neq \emptyset$, for every $\lambda \in S(\tau)$ part~(i) yields $b_*(\lambda) \in F(\tau)$ with $\lambda_* \le b_*(\lambda) \le \lambda$, so $\lambda_* \le \inf S(\tau)$; moreover, if $\lambda_* < \lambda_{\max}$ then $\lambda_* \in S(\tau)$ directly, while if $\lambda_* = \lambda_{\max}$ then picking $\lambda_0 \in S(\tau)$ forces $b_*(\lambda_0) = \lambda_{\max}$ and $g(\lambda_{\max}) = g(\lambda_0) \le \tau$, so $\lambda_* \in S(\tau)$ and $\inf S(\tau) \le \lambda_*$. Part~(iii) holds because $c + \sum w_r \Ind\{s_r > b\} \le \tau \iff \sum w_r \Ind\{s_r > b\} \le \tau - c$. Part~(iv) is immediate from~(i)--(ii). Part~(v) follows because $B$ and $g$ are bijection-invariant and $\lambda_* = \min_{q} (\text{if } g(b_q) \le \tau \text{ then } b_q \text{ else } \lambda_{\max})$ over the fixed finite candidate family $\{ \lambda_{\min}, \lambda_{\max} \} \cup \{ \max(\lambda_{\min}, \min(\lambda_{\max}, s(r))) : r \in I \}$.
\end{proof}

\begin{lemma}[Unconditional monotonicity; \code{genInv\_mono}]\label{lem:geninv-mono}
Let $(I_1, s_1, w_1, c_1, \tau_1)$ and $(I_2, s_2, w_2, c_2, \tau_2)$ share $[\lambda_{\min}, \lambda_{\max}]$ with $\lambda_{\min} \le \lambda_{\max}$. If $g_1(\lambda) - \tau_1 \le g_2(\lambda) - \tau_2$ for all $\lambda \in [\lambda_{\min}, \lambda_{\max}]$, then $\genInv_1 \le \genInv_2$.
\end{lemma}
\begin{proof}
Set $\lambda_2 := \genInv_2 \in [\lambda_{\min}, \lambda_{\max}]$. If $\lambda_2 = \lambda_{\max}$, then $\genInv_1 \le \lambda_{\max} = \lambda_2$. Otherwise $\lambda_2 < \lambda_{\max}$, so Lemma~\ref{lem:geninv-basic}(iv) gives $g_2(\lambda_2) \le \tau_2$, hence $g_1(\lambda_2) \le \tau_1$, and Lemma~\ref{lem:geninv-basic}(iv) yields $\genInv_1 \le \lambda_2$.
\end{proof}

\begin{lemma}[Unconditional tie-free left-limit lower bound; \code{eval\_genInv\_ge\_of\_tie\_free}]\label{lem:geninv-tiefree}
Assume $s : I \to \R$ is injective on $I$, $0 \le w(r) \le W_{\max}$ for all $r \in I$ ($W_{\max} \ge 0$), $\lambda_{\min} \le \lambda_{\max}$, and $\lambda_* := \genInv(I, s, w, c, \lambda_{\min}, \lambda_{\max}, \tau) > \lambda_{\min}$. Then, for every $\tau \in \R$ (even $\tau < 0$ or $\lambda_* = \lambda_{\max}$),
\[
  g(\lambda_*) > \tau - W_{\max}.
\]
\end{lemma}
\begin{proof}
The finite set $B_< := \{b \in B : b < \lambda_*\}$ contains $\lambda_{\min}$. Let $b^- := \max B_< < \lambda_*$ and $\lambda' := (b^- + \lambda_*)/2 \in (\lambda_{\min}, \lambda_*)$. By Lemma~\ref{lem:geninv-basic}(iv), $g(\lambda') > \tau$. Any $r \in I$ with $\lambda' < s(r) \le \lambda_*$ lies in $B$; since $s(r) > b^-$, it cannot belong to $B_<$, forcing $s(r) = \lambda_*$. By injectivity of $s$, at most one $r \in I$ satisfies $s(r) = \lambda_*$, so $g(\lambda') - g(\lambda_*) \le W_{\max}$, whence $g(\lambda_*) > \tau - W_{\max}$.
\end{proof}

\section{Single-Pass Control on Conjunctive AND-DAGs (\OnePass)}\label{sec:onepass}

Throughout Sections~\ref{sec:onepass} and~\ref{sec:multilevel}, fix $m, n \in \N$ ($N := n + 1 \ge 1$), a DAG $G \in \code{DAG m}$, a dataset $(S, V)$ with $S, V : \mathrm{Fin}(n+1) \to \mathrm{Fin}\,m \to \R$, and parameters $\lambda_{\min}, \lambda_{\max}, V_{\max}, \beta : \mathrm{Fin}\,m \to \R$. Our shared finite-sample hypotheses are:
\begin{itemize}[leftmargin=2.8em]
  \item[\textup{(H1)}] $\lambda_{\min}(j) \le \lambda_{\max}(j)$ for all $j \in \mathrm{Fin}\,m$;
  \item[\textup{(H2)}] $S(i, j) \le \lambda_{\max}(j)$ for all $i, j$;
  \item[\textup{(H3)}] $0 \le V(i, j) \le V_{\max}(j)$ for all $i, j$;
  \item[\textup{(H4)}] $\beta_j \ge 0$ for all $j \in \mathrm{Fin}\,m$.
\end{itemize}
For tie-free $O(1/n)$ tightness lower bounds (Theorems~\ref{thm:onepass-lower} and~\ref{thm:multilevel-lower}), we add:
\begin{itemize}[leftmargin=2.8em]
  \item[\textup{(LB1)}] $0 < V_{\min}(j) \le V(i, j) \le V_{\max}(j)$ for all $i, j$, with ratio bound $R \ge 0$ satisfying $V_{\max}(u) / V_{\min}(u) \le R$ for all $u$;
  \item[\textup{(LB2)}] for each $j$, $i \mapsto S(i, j)$ is injective on $\mathrm{Fin}(n+1)$ (tie-free scores);
  \item[\textup{(LB3)}] $\lambda_{\min}(j) < S(i, j)$ for all $i, j$;
  \item[\textup{(LB4)}] repaired ancestor budget condition: $\frac{\beta_j}{V_{\min}(j)} + \sum_{u \in \anc(j)} \frac{\beta_u}{V_{\min}(u)} < 1$ for all $j \in \mathrm{Fin}\,m$.
\end{itemize}

For any activation predicate $A_j$, write $\mathrm{lossOf}(A_j, s, \lambda, v) := v\,\Ind\{A_j \land s > \lambda\}$. On a Class~I conjunctive \textsc{AND}-DAG, reachability is $R_j^{\mathrm{AND}}(i, \lambda) :\iff \forall u \in \anc(j),\ S(i, u) \le \lambda_u$ (proved equivalent to recursive \textsc{AND} in \code{reachAND\_iff\_recAND}), and $L_j^{\mathrm{AND}}(i, \lambda) := V(i, j)\,\Ind\{R_j^{\mathrm{AND}}(i, \lambda) \land S(i, j) > \lambda_j\}$.

\begin{definition}[\OnePass; \code{onePassAlg}]\label{def:onepass}
Given calibration index set $I \subseteq \mathrm{Fin}(n+1)$ (in particular $I = \{0, \dots, n - 1\}$ on calibration data, or $I_{-i} := \mathrm{Fin}(n+1) \setminus \{i\}$ in leave-one-out analysis) and scale $N = n + 1$, define $\hat\lambda_j(I)$ recursively in topological order $j = 0, \dots, m - 1$ by
\begin{equation}\label{eq:onepass-alg}
  \hat\lambda_j(I) := \genInv\!\left(I,\ S(\cdot, j),\ r \mapsto \frac{V(r, j)}{n+1}\,\Ind\{R_j^{\mathrm{AND}}(r, \hat\lambda(I))\},\ \frac{V_{\max}(j)}{n+1},\ \lambda_{\min}(j),\ \lambda_{\max}(j),\ \beta_j\right).
\end{equation}
\end{definition}
Note that~\eqref{eq:onepass-alg} computes exactly $m$ thresholds in a single topological pass, with zero auxiliary levels and zero $\delta$-shrinkage of the budgets $\beta_j$.

\subsection{Exact Finite-Sample Risk Control via Pass-Through Collapse}\label{subsec:onepass-upper}
On the full $(n+1)$-tuple $z$, define the symmetric upper oracle $\Gamma(z)$ recursively in topological order, together with the dominating threshold $\tilde\Gamma_j(z)$ and lower symmetric oracle $\Lambda(z)$:
\begin{align}
  \Gamma_j(z) &:= \genInv\!\left(\mathrm{Fin}(n+1),\ S(\cdot, j),\ r \mapsto \frac{V(r, j)}{n+1}\Ind\{R_j^{\mathrm{AND}}(r, \Gamma)\},\ 0,\ \lambda_{\min}(j),\ \lambda_{\max}(j),\ \beta_j - \frac{V_{\max}(j)}{n+1}\right), \label{eq:gamma-1p}\\
  \tilde\Gamma_j(z) &:= \genInv\!\left(\mathrm{Fin}(n+1),\ S(\cdot, j),\ r \mapsto \frac{V(r, j)}{n+1}\Ind\{R_j^{\mathrm{AND}}(r, \Gamma)\},\ 0,\ \lambda_{\min}(j),\ \lambda_{\max}(j),\ \beta_j\right), \label{eq:gammatilde-1p}\\
  \Lambda_j(z) &:= \genInv\!\left(\mathrm{Fin}(n+1),\ S(\cdot, j),\ r \mapsto \frac{V(r, j)}{n+1}\Ind\{R_j^{\mathrm{AND}}(r, \Lambda)\},\ 0,\ \lambda_{\min}(j),\ \lambda_{\max}(j),\ \beta_j\right). \label{eq:lambda-1p}
\end{align}

\begin{lemma}[Pass-through collapse; \code{onePass\_collapse}]\label{lem:onepass-collapse}
Under~\textup{(H1)}--\textup{(H3)}, for every $i \in \mathrm{Fin}(n+1)$ and every $j \in \mathrm{Fin}\,m$, writing $\hat\lambda := \hat\lambda(I_{-i})$:
\begin{enumerate}[label=(\alph*)]
  \item $\hat\lambda_j \le \Gamma_j(z)$;
  \item if $S(i, u) \le \hat\lambda_u$ for all $u \in \anc(j) \cup \{j\}$, then $\hat\lambda_j = \Gamma_j(z)$.
\end{enumerate}
\end{lemma}
\begin{proof}
We proceed by strong induction on $j$. Let $g_j^+(i, \lambda)$ and $g_j^\Gamma(\lambda)$ denote the $\evalRisk$ functions in~\eqref{eq:onepass-alg} (on $I_{-i}$) and~\eqref{eq:gamma-1p}.
For~(a), the induction hypothesis gives $\hat\lambda_u \le \Gamma_u$ for all $u \in \anc(j)$, so $R_j^{\mathrm{AND}}(r, \hat\lambda) \implies R_j^{\mathrm{AND}}(r, \Gamma)$ for all $r$. Since $L_j^{\mathrm{AND}}(i, \cdot) \ge 0$, for every $\lambda \in [\lambda_{\min}(j), \lambda_{\max}(j)]$,
\[
  g_j^+(i, \lambda) - \beta_j
  = \frac{V_{\max}(j)}{n+1} + \frac{1}{n+1}\sum_{r \neq i} L_j^{\mathrm{AND}}(r, \hat\lambda[j \leftarrow \lambda]) - \beta_j
  \le g_j^\Gamma(\lambda) - \left(\beta_j - \frac{V_{\max}(j)}{n+1}\right),
\]
so Lemma~\ref{lem:geninv-mono} yields $\hat\lambda_j \le \Gamma_j$.

For~(b), assume $S(i, w) \le \hat\lambda_w$ for all $w \in \anc(j) \cup \{j\}$. For every $u \in \anc(j)$, Lemma~\ref{lem:dag-basic}(i) gives $\anc(u) \cup \{u\} \subseteq \anc(j)$ and $u < j$, so the induction hypothesis gives $\hat\lambda_u = \Gamma_u$. Hence $R_j^{\mathrm{AND}}(r, \hat\lambda) \iff R_j^{\mathrm{AND}}(r, \Gamma)$ for all $r$. To prove $\Gamma_j \le \hat\lambda_j$: if $\hat\lambda_j = \lambda_{\max}(j)$, this is trivial. Otherwise $\hat\lambda_j < \lambda_{\max}(j)$, so Lemma~\ref{lem:geninv-basic}(iv) gives $g_j^+(i, \hat\lambda_j) \le \beta_j$. Since $S(i, j) \le \hat\lambda_j$, the $i$-th loss at $\hat\lambda_j$ is zero, so
\[
  g_j^\Gamma(\hat\lambda_j)
  = \frac{1}{n+1}\sum_{r \neq i} L_j^{\mathrm{AND}}(r, \hat\lambda[j \leftarrow \hat\lambda_j]) + 0
  = g_j^+(i, \hat\lambda_j) - \frac{V_{\max}(j)}{n+1}
  \le \beta_j - \frac{V_{\max}(j)}{n+1}.
\]
Lemma~\ref{lem:geninv-basic}(iv) implies $\Gamma_j \le \hat\lambda_j$, giving equality with~(a).
\end{proof}

\begin{theorem}[Theorem~A1: \OnePass\ exact risk control; \code{onePass\_\allowbreak loo\_\allowbreak risk\_\allowbreak le}, \code{onePass\_\allowbreak expected\_\allowbreak risk\_\allowbreak le}]\label{thm:onepass-upper}
Under~\textup{(H1)}--\textup{(H4)}, for every $j \in \mathrm{Fin}\,m$:
\begin{enumerate}[label=(\roman*)]
  \item \textup{(Deterministic leave-one-out bound)}
  \[
    \frac{1}{n+1}\sum_{i \in \mathrm{Fin}(n+1)} L_j^{\mathrm{AND}}\bigl(i, \hat\lambda(I_{-i})\bigr) \le \beta_j.
  \]
  \item \textup{(Exchangeable finite-sample bound)} If $Z = (Z_0, \dots, Z_n)$ is exchangeable under a probability space $P$, $S_j(Z_i)$ and $V_j(Z_i)$ are Borel-measurable, and \textup{(H1)}--\textup{(H4)} hold pointwise on $\Omega$, then calibrating $\hat\lambda := \hat\lambda(Z_{0:n-1})$ on the first $n$ samples yields
  \[
    \E\Bigl[L_j^{\mathrm{AND}}\bigl(Z_n, \hat\lambda(Z_{0:n-1})\bigr)\Bigr] \le \beta_j.
  \]
\end{enumerate}
\end{theorem}
\begin{proof}
For~(i), we first prove pointwise domination (\code{onePass\_pointwise\_dom}): for every $i$,
\begin{equation}\label{eq:onepass-pt-dom}
  L_j^{\mathrm{AND}}(i, \hat\lambda(I_{-i})) \le V(i, j)\,\Ind\bigl\{R_j^{\mathrm{AND}}(i, \Gamma) \land S(i, j) > \tilde\Gamma_j\bigr\}.
\end{equation}
If the left-hand side is $0$,~\eqref{eq:onepass-pt-dom} is trivial. Otherwise $R_j^{\mathrm{AND}}(i, \hat\lambda(I_{-i}))$ holds and $S(i, j) > \hat\lambda_j(I_{-i})$. Applying Lemma~\ref{lem:onepass-collapse}(b) to every $u \in \anc(j)$ gives $\hat\lambda_u(I_{-i}) = \Gamma_u(z)$ on $\anc(j)$, so $R_j^{\mathrm{AND}}(r, \hat\lambda(I_{-i}))$ is equivalent to $R_j^{\mathrm{AND}}(r, \Gamma)$ for every $r$. Since $L_j^{\mathrm{AND}}(i, \cdot) \le V_{\max}(j)$, we obtain $g_j^\Gamma(\lambda) \le g_j^+(i, \lambda)$ for every $\lambda \in [\lambda_{\min}(j), \lambda_{\max}(j)]$, so Lemma~\ref{lem:geninv-mono} gives $\tilde\Gamma_j \le \hat\lambda_j(I_{-i}) < S(i, j)$, proving~\eqref{eq:onepass-pt-dom}. Averaging~\eqref{eq:onepass-pt-dom} over $i \in \mathrm{Fin}(n+1)$ yields $\le g_j^\Gamma(\tilde\Gamma_j) \le \beta_j$ by~\textup{(H2)}, \textup{(H4)}, and Lemma~\ref{lem:geninv-basic}(iv).

For~(ii), let $F(z, i) := L_j^{\mathrm{AND}}(z_i, \hat\lambda(z_{-i}))$. By Lemma~\ref{lem:geninv-basic}(v) and induction on $u$, $\hat\lambda$ is permutation-invariant on its calibration set and Borel-measurable; applying the transposition $\sigma_i = (i\ n)$ gives $F(z \circ \sigma_i, n) = F(z, i)$. Exchangeability implies $\E[F(Z, n)] = \E[F(Z, i)]$ for all $i$, so
\[
  \E\bigl[L_j^{\mathrm{AND}}(Z_n, \hat\lambda(Z_{0:n-1}))\bigr]
  = \E[F(Z, n)]
  = \E\!\left[\frac{1}{n+1}\sum_{i=0}^n F(Z, i)\right]
  \le \beta_j. \qedhere
\]
\end{proof}

\begin{remark}[Why sequential chains are unaffected by the Lemma~5.9 error in~\cite{JoshiEtAl2025}; prose argument, not formalized in Lean]\label{rem:why-chains-survived}
On any \textsc{AND}-DAG (including a sequential chain), running the multi-level recursion in the parametrization of~\cite{JoshiEtAl2025} (offset $V_{\max}(j)/(n+1)$, level-$k$ target $\beta_j - (k-1)\delta_j$) with \emph{any} shift $\delta_j \ge 0$ satisfies $\hat\lambda_u^{(2k)} \le \hat\lambda_u^{(2k+2)}$ by monotonicity in $k$; repeating the proof of Lemma~\ref{lem:onepass-collapse} at level $k$ with target $\beta_j - (k-1)\delta_j - V_{\max}(j)/(n+1)$ yields exact control for every $\delta_j \ge 0$. Thus the shift $\delta_j^{\mathrm{buggy}} = (V_j^{\max} - V_j^{\min})/(n+1)$ of~\cite{JoshiEtAl2025} still yields risk control on chains, whereas it can fail on non-\textsc{AND} DAGs (Proposition~\ref{prop:e1b}).
\end{remark}

\subsection{Tie-Free \texorpdfstring{$O(1/n)$}{O(1/n)} Tightness for \OnePass}\label{subsec:onepass-lower}
Define recursively on $j \in \mathrm{Fin}\,m$ the jump-set constant
\begin{equation}\label{eq:h-onepass}
  h_j^{\mathrm{1pass}} := V_{\max}(j)\sum_{u \in \anc(j)} \frac{2 V_{\max}(u) + h_u^{\mathrm{1pass}}}{V_{\min}(u)}.
\end{equation}

\begin{lemma}[Ancestor recursion closed form; \code{anc\_recursion\_closed\_form}]\label{lem:anc-closed}
Suppose $c \ge 0$, $R \ge 0$, $0 < V_{\min}(u)$, $0 \le V_{\max}(u)$, and $V_{\max}(u)/V_{\min}(u) \le R$ for all $u \in \mathrm{Fin}\,m$. If $h : \mathrm{Fin}\,m \to \R$ satisfies $h_j = V_{\max}(j)\sum_{u \in \anc(j)} (c V_{\max}(u) + h_u)/V_{\min}(u)$ for all $j$, then
\[
  h_j \le c V_{\max}(j)\Bigl((1 + R W_{\mathrm{anc}}(j))^{d(j)} - 1\Bigr) \qquad \forall j \in \mathrm{Fin}\,m.
\]
\end{lemma}
\begin{proof}
By strong induction on $j$. If $d(j) = 0$, then $\anc(j) = \emptyset$ and $h_j = 0$. If $d(j) \ge 1$, set $W_j := W_{\mathrm{anc}}(j)$ and $x := 1 + R W_j \ge 1$. For each $u \in \anc(j)$, Lemma~\ref{lem:dag-basic}(ii),(v) gives $d(u) < d(j)$ and $W_{\mathrm{anc}}(u) \le W_j$, so the induction hypothesis implies $(c V_{\max}(u) + h_u)/V_{\min}(u) \le c R x^{d(u)}$. Partitioning $\anc(j)$ by layer $r = d(u) \in \{0, \dots, d(j) - 1\}$ (each layer has size $\le W_j$) and applying $(x - 1)\sum_{r=0}^{d(j)-1} x^r = x^{d(j)} - 1$ gives
\[
  \sum_{u \in \anc(j)} \frac{c V_{\max}(u) + h_u}{V_{\min}(u)}
  \le \sum_{r=0}^{d(j)-1} W_j (c R x^r)
  = c (x - 1)\sum_{r=0}^{d(j)-1} x^r
  = c (x^{d(j)} - 1). \qedhere
\]
\end{proof}

\begin{theorem}[Theorem~A2: \OnePass\ tie-free $O(1/n)$ tightness; \code{onePass\_loo\_risk\_gt}, \code{onePass\_expected\_risk\_ge}]\label{thm:onepass-lower}
Under~\textup{(H1)}--\textup{(H4)} and~\textup{(LB1)}--\textup{(LB4)}, for every $j \in \mathrm{Fin}\,m$:
\begin{enumerate}[label=(\roman*)]
  \item \textup{(Deterministic leave-one-out lower bound)}
  \[
    \frac{1}{n+1}\sum_{i \in \mathrm{Fin}(n+1)} L_j^{\mathrm{AND}}\bigl(i, \hat\lambda(I_{-i})\bigr)
    > \beta_j - \frac{2 V_{\max}(j)\bigl(1 + R W_{\mathrm{anc}}(j)\bigr)^{d(j)}}{n+1}.
  \]
  \item \textup{(Exchangeable expectation lower bound)} Under the exchangeability hypotheses of Theorem~\ref{thm:onepass-upper}(ii) together with~\textup{(LB1)}--\textup{(LB4)} pointwise on $\Omega$,
  \[
    \E\Bigl[L_j^{\mathrm{AND}}\bigl(Z_n, \hat\lambda(Z_{0:n-1})\bigr)\Bigr]
    \ge \beta_j - \frac{2 V_{\max}(j)\bigl(1 + R W_{\mathrm{anc}}(j)\bigr)^{d(j)}}{n+1}.
  \]
\end{enumerate}
\end{theorem}
\begin{proof}
First, strong induction on $j$ using Lemma~\ref{lem:geninv-mono} yields the bracket $\Lambda_j(z) \le \hat\lambda_j(I_{-i}) \le \Gamma_j(z)$ for all $i, j$ (\code{onePass\_lower\_bracket}). Second, we prove non-vacuity $\lambda_{\min}(j) < \Lambda_j \le \Gamma_j$ (\code{onePass\_nonvacuity}): for every $u$, Lemma~\ref{lem:geninv-basic}(iv) gives $g_u^\Lambda(\Lambda_u) \le \beta_u$, so $|\{i : R_u^{\mathrm{AND}}(i, \Lambda) \land S(i, u) > \Lambda_u\}| / (n+1) \le \beta_u / V_{\min}(u)$. Whenever $\neg R_j^{\mathrm{AND}}(i, \Lambda)$, taking the smallest $u \in \anc(j)$ with $S(i, u) > \Lambda_u$ satisfies $R_u^{\mathrm{AND}}(i, \Lambda)$, so by union bound and~\textup{(LB4)},
\[
  \frac{1}{n+1}\bigl|\{i : R_j^{\mathrm{AND}}(i, \Lambda)\}\bigr|
  \ge 1 - \sum_{u \in \anc(j)} \frac{\beta_u}{V_{\min}(u)} > \frac{\beta_j}{V_{\min}(j)}.
\]
By~\textup{(LB1)} and~\textup{(LB3)}, $g_j^\Lambda(\lambda_{\min}(j)) > \beta_j$, forcing $\lambda_{\min}(j) < \Lambda_j \le \Gamma_j$.

Third, define $J_j := \{i : R_j^{\mathrm{AND}}(i, \Gamma) \land \neg R_j^{\mathrm{AND}}(i, \Lambda)\}$. We prove $V_{\max}(j)|J_j| \le h_j^{\mathrm{1pass}}$ by strong induction on $j$ (\code{onePass\_jump\_bound}): taking the smallest $u \in \anc(j)$ with $S(i, u) > \Lambda_u$ covers $J_j \subseteq \bigcup_{u \in \anc(j)} I_u$, where $I_u := \{i : R_u^{\mathrm{AND}}(i, \Lambda) \land \Lambda_u < S(i, u) \le \Gamma_u\}$. Pointwise comparison on $i$ yields
\[
  \frac{V_{\min}(u)}{n+1}|I_u|
  \le g_u^\Lambda(\Lambda_u) - g_u^\Gamma(\Gamma_u) + \frac{V_{\max}(u)}{n+1}|J_u|.
\]
Here $g_u^\Lambda(\Lambda_u) \le \beta_u$, while $\Gamma_u > \lambda_{\min}(u)$, \textup{(LB2)}, and Lemma~\ref{lem:geninv-tiefree} (target $\beta_u - V_{\max}(u)/(n+1)$, weight cap $V_{\max}(u)/(n+1)$) yield $g_u^\Gamma(\Gamma_u) > \beta_u - 2 V_{\max}(u)/(n+1)$. Hence $|I_u| \le (2 V_{\max}(u) + h_u^{\mathrm{1pass}})/V_{\min}(u)$ by induction, closing the bound $V_{\max}(j)|J_j| \le h_j^{\mathrm{1pass}}$.

Finally, using $\Lambda \le \hat\lambda(I_{-i}) \le \Gamma$, we have
\[
  \frac{1}{n+1}\sum_{i=0}^n L_j^{\mathrm{AND}}(i, \hat\lambda(I_{-i}))
  \ge g_j^\Gamma(\Gamma_j) - \frac{V_{\max}(j)}{n+1}|J_j|
  > \beta_j - \frac{2 V_{\max}(j) + h_j^{\mathrm{1pass}}}{n+1}.
\]
Applying Lemma~\ref{lem:anc-closed} with $c = 2$ proves~(i), and taking expectations as in Theorem~\ref{thm:onepass-upper}(ii) gives~(ii).
\end{proof}

\subsection{Exact Structural IFF Characterization and Depth-1 Refinement of \OnePass}\label{subsec:onepass-iff}
A \emph{recursive monotone Boolean gate family} $\Phi$ on $G$ (\code{RecMonotoneGate}) assigns to each $j \in \mathrm{Fin}\,m$ a Boolean function $\phi_j : (\mathrm{Fin}\,m \to \mathrm{Bool}) \to \mathrm{Bool}$ depending only on $\pa(j)$, monotone on $\pa(j)$, and satisfying $\phi_j(\mathbf{1}) = \mathrm{true}$. Its expanded ancestor Boolean function $\Psi_j(x)$ (\code{evalRecBool}) is defined recursively by $\Psi_j(x) := \mathrm{true}$ if $\pa(j) = \emptyset$, and $\Psi_j(x) := \phi_j(u \mapsto \Psi_u(x) \land x_u)$ otherwise; the induced reachability predicate is $R_j(i, \lambda) :\iff \Psi_j(u \mapsto \Ind\{S(i, u) \le \lambda_u\}) = \mathrm{true}$. Call node $j$ \emph{conjunctive} (\code{IsConjunctiveNode}) if there exists $Q_j \subseteq \anc(j)$ such that $\Psi_j(x) = \mathrm{true} \iff \forall u \in Q_j,\ x_u = \mathrm{true}$. (Testing $\Psi_j$ rather than local $\phi_j$ is essential: on a transitive triangle $0 \to 1, 0 \to 2, 1 \to 2$ with $\phi_2(x_0, x_1) = x_0 \lor x_1$, the local gate is \textsc{OR}, yet $\Psi_2(x) = x_0 \lor (x_0 \land x_1) = x_0$ is conjunctive!)

Let $\hat\lambda^{\mathrm{1pass},\Phi}(I)$ (\code{onePassRecAlg}) denote the single-pass algorithm~\eqref{eq:onepass-alg} with $R_j^{\mathrm{AND}}$ replaced by $R_j$.

\begin{theorem}[Theorem~A3: Exact IFF for \OnePass; \code{onePass\_\allowbreak iff\_\allowbreak conjunctive}]\label{thm:onepass-iff}
For any $G \in \code{DAG m}$ and any recursive monotone gate family $\Phi$ on $G$, \OnePass\ satisfies the leave-one-out bound
\[
  \frac{1}{n+1}\sum_{i=0}^n \mathrm{lossOf}\bigl(R_j(i, \hat\lambda^{\mathrm{1pass},\Phi}(I_{-i})), S(i,j), \hat\lambda^{\mathrm{1pass},\Phi}_j(I_{-i}), V(i,j)\bigr) \le \beta_j
\]
for all $n \in \N$, all data $(S, V, \lambda_{\min}, \lambda_{\max}, V_{\max}, \beta)$ satisfying~\textup{(H1)}--\textup{(H4)}, and all $j \in \mathrm{Fin}\,m$, \emph{if and only if} every node $j \in \mathrm{Fin}\,m$ is conjunctive.
\end{theorem}
\begin{proof}
($\Leftarrow$) Suppose each $\Psi_j$ is conjunctive with support $Q_j \subseteq \anc(j)$. We claim $u \in Q_j \implies Q_u \subseteq Q_j$: if $w \in Q_u \setminus Q_j$, then at $x = \Ind_{Q_j}$ we have $x_w = \mathrm{false}$, so $\Psi_u(x) = \mathrm{false}$, whence flipping $x_u$ leaves $\Psi_v(x) \land x_v$ invariant for every $v$ (\code{evalRecBool\_flip\_inactive}), contradicting $u \in Q_j$. Defining the reduced DAG $G'$ with $\pa'(j) := Q_j$, we have $\anc_{G'}(j) = Q_j$, so $R_j$ coincides identically with $R_j^{\mathrm{AND}}$ on $G'$ and Theorem~\ref{thm:onepass-upper}(i) applies.

($\Rightarrow$) Suppose some node is non-conjunctive, and let $j^*$ be the smallest such index; thus every $u < j^*$ is conjunctive with support $Q_u \subseteq \anc(u)$. Because $\Psi_{j^*}$ is monotone, $\Psi_{j^*}(\mathbf{1}) = \mathrm{true}$, and $\Psi_{j^*}$ is not a conjunction, there exists an inclusion-maximal false subset $F \subsetneq \anc(j^*)$ (i.e., $\Psi_{j^*}(\Ind_F) = \mathrm{false}$ and $\Psi_{j^*}(\Ind_{F \cup \{v\}}) = \mathrm{true}$ for all $v \in \anc(j^*) \setminus F$) omitting at least two distinct elements $a_1, a_2 \in \anc(j^*) \setminus F$ (otherwise every maximal false set omits a unique $v_F$, making $\Psi_{j^*} = \bigwedge_F x_{v_F}$ conjunctive). Necessarily $Q_{a_1} \subseteq F$ and $Q_{a_2} \subseteq F$: if some $w \in Q_{a_k} \setminus F$, then $x_w = \mathrm{false}$ at both $\Ind_F$ and $\Ind_{F \cup \{a_k\}}$, forcing $\Psi_{a_k} = \mathrm{false}$ at both and hence $\Psi_{j^*}(\Ind_F) = \Psi_{j^*}(\Ind_{F \cup \{a_k\}})$, a contradiction.

We now embed the $3$-point \textsc{OR} V-graph witness of Proposition~\ref{prop:e3a} at $(a_1, a_2, j^*)$: set $n = 2$ ($N = 3$), $\Lambda_w = [0, 3]$, $V_{\max}(w) = 1$, and $\beta_w = 2/3$ for all $w$; for $w \in F$ set $S(\cdot, w) \equiv 0$, $V(\cdot, w) \equiv 0$ (so $w$ always passes); for $w \notin F \cup \{a_1, a_2, j^*\}$ set $S(\cdot, w) \equiv 3$, $V(\cdot, w) \equiv 0$ (so $\hat\lambda_w = 0$ and $w$ always fails); and assign the three coordinates $(a_1, a_2, j^*)$ the exact scores and weights of Proposition~\ref{prop:e3a}. Because $Q_{a_k} \subseteq F$, both $a_1$ and $a_2$ have $R_{a_k} \equiv \mathrm{true}$; by maximality of $F$, $R_{j^*}$ evaluates identically to $(S_{a_1} \le \lambda_{a_1}) \lor (S_{a_2} \le \lambda_{a_2})$, producing leave-one-out risk $1 > 2/3 = \beta_{j^*}$, contradicting universal control.
\end{proof}

\begin{theorem}[Theorem~A4: Depth-$1$ constant-source-weight refinement; \code{onePass\_\allowbreak depth1\_\allowbreak const\_\allowbreak source\_\allowbreak weight}]\label{thm:onepass-depth1}
Let $G \in \code{DAG m}$ have depth $D \le 1$, let $\Phi$ be any recursive monotone gate family on $G$, and assume~\textup{(H1)}--\textup{(H4)}. If every source $u$ ($\pa(u) = \emptyset$) has constant maximal weight $V(i, u) = V_{\max}(u)$ for all $i \in \mathrm{Fin}(n+1)$, then \OnePass\ satisfies
\[
  \frac{1}{n+1}\sum_{i=0}^n L_j\bigl(i, \hat\lambda^{\mathrm{1pass},\Phi}(I_{-i})\bigr) \le \beta_j \qquad \forall j \in \mathrm{Fin}\,m.
\]
\end{theorem}
\begin{proof}
For every source $u$, let $\Lambda_u^{\mathrm{src}} := \genInv(\mathrm{Fin}(n+1), S(\cdot, u), r \mapsto V(r, u)/(n+1), 0, \lambda_{\min}(u), \lambda_{\max}(u), \beta_u)$. By Lemma~\ref{lem:geninv-mono}, $\Lambda_u^{\mathrm{src}} \le \hat\lambda_u(I_{-i})$ for every $i$. Conversely, if $S(i, u) > \Lambda_u^{\mathrm{src}}$, then $\Lambda_u^{\mathrm{src}} < \lambda_{\max}(u)$ by~\textup{(H2)}, so $V(i, u) = V_{\max}(u)$ implies
\[
  g_u^+(i, \Lambda_u^{\mathrm{src}})
  = \frac{V_{\max}(u)}{n+1} + \frac{1}{n+1}\sum_{r \neq i} V(r, u)\Ind\{S(r, u) > \Lambda_u^{\mathrm{src}}\}
  = g_u^{\mathrm{sym}}(\Lambda_u^{\mathrm{src}}) \le \beta_u,
\]
giving $\hat\lambda_u(I_{-i}) \le \Lambda_u^{\mathrm{src}} < S(i, u)$. Thus $S(i, u) \le \hat\lambda_u(I_{-i}) \iff S(i, u) \le \Lambda_u^{\mathrm{src}}$ for every source $u$ and every $i$. Since $D \le 1$, every parent of any node $j$ is a source; hence $R_j(i, \hat\lambda(I_{-i})) \iff R_j(i, \Lambda^{\mathrm{src}})$, while for $r \neq i$, monotonicity of $\Phi$ and $\Lambda_u^{\mathrm{src}} \le \hat\lambda_u(I_{-i})$ imply $R_j(r, \Lambda^{\mathrm{src}}) \implies R_j(r, \hat\lambda(I_{-i}))$. Defining $\Lambda_j := \genInv(\mathrm{Fin}(n+1), S(\cdot, j), r \mapsto \frac{V(r, j)}{n+1}\Ind\{R_j(r, \Lambda^{\mathrm{src}})\}, 0, \lambda_{\min}(j), \lambda_{\max}(j), \beta_j)$, Lemma~\ref{lem:geninv-mono} gives $\Lambda_j \le \hat\lambda_j(I_{-i})$, hence $L_j(i, \hat\lambda(I_{-i})) \le V(i, j)\Ind\{R_j(i, \Lambda^{\mathrm{src}}) \land S(i, j) > \Lambda_j\}$. Averaging over $i$ yields $\le \beta_j$.
\end{proof}

Proposition~\ref{prop:e4} shows that Theorem~\ref{thm:onepass-depth1} is sharp in depth: with constant unit weights $V \equiv 1$, depth $D = 2$ is the exact minimal depth at which \OnePass\ fails on a recursive \textsc{OR} DAG.

\section{Multi-Level and Signed DAG Control (\SignedDAG\ and \MultiLevel)}\label{sec:multilevel}

\subsection{Bimonotone Activations and NNF Splitting}\label{subsec:bimonotone}
A \emph{bimonotone ancestor-local activation} (\code{Bimonotone\allowbreak Activation}) is a predicate $A_j(i, \lambda^+, \lambda^-)$ depending on $(\lambda^+, \lambda^-)$ only through $\{(\lambda_u^+, \lambda_u^-) : u \in \anc(j)\}$ and satisfying
\[
  \bigl(\forall u \in \anc(j),\ \lambda_u^+ \le \tilde\lambda_u^+ \land \tilde\lambda_u^- \le \lambda_u^-\bigr)
  \implies \bigl(A_j(i, \lambda^+, \lambda^-) \implies A_j(i, \tilde\lambda^+, \tilde\lambda^-)\bigr).
\]
The diagonal event at threshold vector $\lambda$ is $E_j(i, \lambda) := A_j(i, \lambda, \lambda) \land (S(i, j) > \lambda_j)$ with loss $L_j(i, \lambda) := V(i, j)\Ind\{E_j(i, \lambda)\}$. A Class~I--III \emph{monotone activation} $A_j^{\mathrm{mono}}(i, \lambda)$ (\code{MonotoneActivation}) embeds immediately by setting $A_j(i, \lambda^+, \lambda^-) := A_j^{\mathrm{mono}}(i, \lambda^+)$.

\begin{lemma}[NNF bimonotone splitting; \code{nnf\_bimonotone\_split}]\label{lem:nnf-split}
Let \code{BoolFormula m} be the inductive syntax generated by Boolean constants, score-pass atoms $S_u \le \lambda_u$, recursive reachability atoms $R_u$, negation $\neg$, conjunction $\land$, and disjunction $\lor$. Given any bimonotone $R(\lambda^+, \lambda^-, u)$, define $\mathrm{split}(f, \lambda^+, \lambda^-)$ structurally by mapping $(S_u \le \lambda_u) \mapsto (S_u \le \lambda_u^+)$, $R_u \mapsto R(\lambda^+, \lambda^-, u)$, $\neg f \mapsto \neg \mathrm{split}(f, \lambda^-, \lambda^+)$, and preserving $\land, \lor$. Then $\mathrm{split}(f, \cdot, \cdot)$ is bimonotone and agrees identically with standard Boolean evaluation on the diagonal $\lambda^+ = \lambda^- = \lambda$.
\end{lemma}
\begin{proof}
Immediate structural induction on $f$; the negation step swaps $(\lambda^+, \lambda^-)$ and reverses the implication direction via contraposition.
\end{proof}

\subsection{Unified Integer-Level Algorithm and Interlacing Sandwich}\label{subsec:signed-alg}
Set the repaired shift $\delta_j := V_{\max}(j) / (n + 1)$ for each $j \in \mathrm{Fin}\,m$.

\begin{definition}[\SignedDAG\ and \MultiLevel; \code{signedEvenAlg}, \code{multiLevelAlg}]\label{def:signed-ml}
Given calibration index set $I$ and scale $N = n + 1$, define $\hat\lambda_j^{(2k)}(I)$ recursively in topological order $j \in \mathrm{Fin}\,m$, simultaneously for all $k \in \Z$, by the unified zero-offset formula
\begin{equation}\label{eq:signed-alg}
\begin{aligned}
  \hat\lambda_j^{(2k)}(I) := \genInv\Bigl(&I,\ S(\cdot, j),\ r \mapsto \tfrac{V(r, j)}{n+1}\Ind\bigl\{A_j\bigl(r, \hat\lambda^{(2k+2)}(I), \hat\lambda^{(2-2k)}(I)\bigr)\bigr\},\\
  &0,\ \lambda_{\min}(j),\ \lambda_{\max}(j),\ \beta_j - k\delta_j\Bigr).
\end{aligned}
\end{equation}
The algorithm outputs $\hat\lambda_j^{\mathrm{out}}(I) := \hat\lambda_j^{(2)}(I)$ (level $k = 1$). By Lemma~\ref{lem:geninv-basic}(iii),~\eqref{eq:signed-alg} is identical to offset $+\delta_j$ with target $\beta_j - (k-1)\delta_j$. Specializing to a monotone activation $A_j(r, \lambda^+, \lambda^-) = A_j^{\mathrm{mono}}(r, \lambda^+)$ defines \MultiLevel.

Similarly, on the full $(n+1)$-tuple $z$, define the symmetric odd oracles $\Gamma_j^{(2k-1)}(z)$ (\code{symOddOracle}, indexed by $k \in \Z$) by
\begin{equation}\label{eq:sym-odd}
\begin{aligned}
  \Gamma_j^{(2k-1)}(z) := \genInv\Bigl(&\mathrm{Fin}(n+1),\ S(\cdot, j),\ r \mapsto \tfrac{V(r, j)}{n+1}\Ind\bigl\{A_j\bigl(r, \Gamma^{(2k+1)}(z), \Gamma^{(3-2k)}(z)\bigr)\bigr\},\\
  &0,\ \lambda_{\min}(j),\ \lambda_{\max}(j),\ \beta_j - (k - 1)\delta_j\Bigr).
\end{aligned}
\end{equation}
\end{definition}

\begin{lemma}[Bimonotone interlacing sandwich \& table truncation; \code{signed\_\allowbreak sandwich}, \code{signed\_\allowbreak level\_\allowbreak window\_\allowbreak step}]\label{lem:signed-sandwich}
Under~\textup{(H1)}--\textup{(H3)}:
\begin{enumerate}[label=(\roman*)]
  \item For all $j \in \mathrm{Fin}\,m$, all $k \in \Z$, and all $i \in \mathrm{Fin}(n+1)$,
  \begin{equation}\label{eq:sandwich}
    \Gamma_j^{(2k-1)}(z) \le \hat\lambda_j^{(2k)}(I_{-i}) \le \Gamma_j^{(2k+1)}(z).
  \end{equation}
  \item Evaluating the output level $k = 1$ at all nodes reads $\hat\lambda_u^{(2k)}$ only for integers $k \in [1 - H(u), 1 + H(u)]$, a total of $\sum_{u \in \mathrm{Fin}\,m} (2 H(u) + 1) \le m(2D + 1)$ thresholds. When $A_j$ is monotone (ignoring $\lambda^-$), only $k \in \{1, \dots, H(u) + 1\}$ are read, totaling $\sum_{u \in \mathrm{Fin}\,m} (H(u) + 1) \le m(D + 1)$ thresholds.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(i), we induct strongly on $j$ while quantifying over all $k \in \Z$. For every $u \in \anc(j)$, the induction hypothesis at $k' = k + 1$ gives $\Gamma_u^{(2k+1)} \le \hat\lambda_u^{(2k+2)} \le \Gamma_u^{(2k+3)}$, and at $k' = 1 - k$ gives $\Gamma_u^{(1-2k)} \le \hat\lambda_u^{(2-2k)} \le \Gamma_u^{(3-2k)}$. By bimonotonicity of $A_j$, for every $r \in \mathrm{Fin}(n+1)$,
\[
  A_j(r, \Gamma^{(2k+1)}, \Gamma^{(3-2k)}) \implies A_j(r, \hat\lambda^{(2k+2)}, \hat\lambda^{(2-2k)}) \implies A_j(r, \Gamma^{(2k+3)}, \Gamma^{(1-2k)}).
\]
Let $S_{2k-1}(\lambda)$, $T_{2k}(i, \lambda)$, and $S_{2k+1}(\lambda)$ denote the zero-offset empirical sums in $\Gamma_j^{(2k-1)}$, $\hat\lambda_j^{(2k)}(I_{-i})$, and $\Gamma_j^{(2k+1)}$. Since $0 \le V(i, j) \le V_{\max}(j)$,
\[
  S_{2k-1}(\lambda) - \bigl(\beta_j - (k - 1)\delta_j\bigr)
  \le T_{2k}(i, \lambda) + \delta_j - \bigl(\beta_j - (k - 1)\delta_j\bigr)
  = T_{2k}(i, \lambda) - (\beta_j - k\delta_j)
  \le S_{2k+1}(\lambda) - (\beta_j - k\delta_j).
\]
Because the target of $\Gamma_j^{(2(k+1)-1)} = \Gamma_j^{(2k+1)}$ is $\beta_j - k\delta_j$ and its negative ancestor index is $3 - 2(k+1) = 1 - 2k$, applying Lemma~\ref{lem:geninv-mono} to both inequalities yields~\eqref{eq:sandwich}.

For~(ii), if $1 - H(j) \le k \le 1 + H(j)$ and $u \in \anc(j)$, then $H(u) \ge H(j) + 1$ by Lemma~\ref{lem:dag-basic}(ii), so both $k + 1$ and $1 - k$ lie in $[1 - H(u), 1 + H(u)]$. For monotone $A_j$, only $k + 1$ is queried, staying inside $[1, 1 + H(u)]$. Summing via Lemma~\ref{lem:dag-basic}(iv) gives the table-size bounds.
\end{proof}

\begin{theorem}[Theorem~D: \SignedDAG\ exact risk control; \code{signed\_\allowbreak loo\_\allowbreak risk\_\allowbreak le}, \code{signed\_\allowbreak expected\_\allowbreak risk\_\allowbreak le}]\label{thm:signed-upper}
Under~\textup{(H1)}--\textup{(H4)}, for every bimonotone ancestor-local activation $A$ on $G$ (Classes~I--IV) and every $j \in \mathrm{Fin}\,m$, \SignedDAG\ with repaired shift $\delta_j = V_{\max}(j)/(n+1)$ satisfies
\[
  \frac{1}{n+1}\sum_{i \in \mathrm{Fin}(n+1)} L_j\bigl(i, \hat\lambda^{(2)}(I_{-i})\bigr) \le \beta_j.
\]
Under exchangeability and Borel measurability of $S_j(Z_i)$, $V_j(Z_i)$, and the activation set $\{\omega : A_j(Z_r(\omega), \allowbreak \lambda^+(\omega), \allowbreak \lambda^-(\omega))\}$ for all measurable random thresholds $\lambda^+, \lambda^-$, calibrating on $Z_{0:n-1}$ satisfies $\E[L_j(Z_n, \hat\lambda^{(2)}(Z_{0:n-1}))] \le \beta_j$.
\end{theorem}
\begin{proof}
At $k = 1$, Lemma~\ref{lem:signed-sandwich}(i) gives $\Gamma_u^{(1)} \le \hat\lambda_u^{(2)}(I_{-i}) \le \Gamma_u^{(3)}$ for all $u$. By bimonotonicity of $A_j$, $A_j(i, \hat\lambda^{(2)}, \hat\lambda^{(2)}) \implies A_j(i, \Gamma^{(3)}, \Gamma^{(1)})$, while $S(i, j) > \hat\lambda_j^{(2)} \implies S(i, j) > \Gamma_j^{(1)}$. Hence
\[
  L_j\bigl(i, \hat\lambda^{(2)}(I_{-i})\bigr)
  \le V(i, j)\,\Ind\bigl\{A_j(i, \Gamma^{(3)}, \Gamma^{(1)}) \land S(i, j) > \Gamma_j^{(1)}\bigr\}.
\]
Averaging over $i$ yields $S_1(\Gamma_j^{(1)}) \le \beta_j$ by~\textup{(H2)}, \textup{(H4)}, and Lemma~\ref{lem:geninv-basic}(iv). The exchangeability lift follows identically to Theorem~\ref{thm:onepass-upper}(ii) using permutation invariance and Borel measurability of $\hat\lambda^{(2)}$.
\end{proof}

\begin{theorem}[Theorem~B1: \MultiLevel\ risk control; \code{multiLevel\_\allowbreak loo\_\allowbreak risk\_\allowbreak le}]\label{thm:multilevel-upper}
Specializing Theorem~\ref{thm:signed-upper} to any monotone ancestor-local activation (Classes~I--III), \MultiLevel\ uses at most $m(D + 1)$ thresholds and guarantees both deterministic leave-one-out risk $\le \beta_j$ and exchangeable expected risk $\E[L_j(Z_n, \hat\lambda^{(2)}(Z_{0:n-1}))] \le \beta_j$ (\code{multiLevel\_\allowbreak expected\_\allowbreak risk\_\allowbreak le}) for all $j \in \mathrm{Fin}\,m$.
\end{theorem}

\subsection{Sharp Fixed-Gap \texorpdfstring{$O(1/n)$}{O(1/n)} Tightness on Class~II Recursive Monotone DAGs}\label{subsec:multilevel-lower}
We now restrict to Class~II recursive monotone Boolean reachability $R_j(i, \lambda)$ induced by $\Phi \in \code{RecMonotoneGate G}$.

\begin{lemma}[Backward-walk lemmas; \code{backward\_walk\_false}, \code{backward\_walk\_diff}]\label{lem:backward-walk}
For any $i$, $j \in \mathrm{Fin}\,m$, and threshold vectors $\lambda, \lambda' : \mathrm{Fin}\,m \to \R$:
\begin{enumerate}[label=(\roman*)]
  \item If $\neg R_j(i, \lambda)$, then $\exists u \in \anc(j)$ such that $R_u(i, \lambda) \land S(i, u) > \lambda_u$.
  \item If $\lambda \le \lambda'$ coordinatewise on $\anc(j)$ and $R_j(i, \lambda') \land \neg R_j(i, \lambda)$, then $\exists u \in \anc(j)$ such that $R_u(i, \lambda) \land \lambda_u < S(i, u) \le \lambda'_u$.
\end{enumerate}
\end{lemma}
\begin{proof}
Both parts proceed by strong induction on $j$. For~(i), $\neg R_j$ forces $\pa(j) \neq \emptyset$. Since $\phi_j(\mathbf{1}) = \mathrm{true}$, some $v \in \pa(j)$ has $\neg(R_v(i, \lambda) \land S(i, v) \le \lambda_v)$. If $R_v(i, \lambda)$ holds, then $u = v \in \anc(j)$ works; otherwise the induction hypothesis on $v < j$ produces $u \in \anc(v) \subseteq \anc(j)$. For~(ii), $R_j(i, \lambda') \land \neg R_j(i, \lambda)$ forces $\pa(j) \neq \emptyset$, and monotonicity of $\phi_j$ produces $v \in \pa(j)$ with $R_v(i, \lambda') \land S(i, v) \le \lambda'_v$ true and $R_v(i, \lambda) \land S(i, v) \le \lambda_v$ false. If $R_v(i, \lambda)$ holds, then $\lambda_v < S(i, v) \le \lambda'_v$ and $u = v$ works; otherwise $R_v(i, \lambda') \land \neg R_v(i, \lambda)$ and the induction hypothesis on $v < j$ yields $u \in \anc(v) \subseteq \anc(j)$.
\end{proof}

In the monotone case, index the symmetric odd oracles simply by $\Gamma(k, u) := \Gamma_u^{(2k-1)}(z)$ ($k \in \Z$), so $\Gamma(k, u) \le \Gamma(k', u)$ whenever $k \le k'$. For integer gap $t \ge 1$, define recursively
\begin{equation}\label{eq:h-multilevel}
  h_j(t) := V_{\max}(j)\sum_{u \in \anc(j)} \frac{(t + 1) V_{\max}(u) + h_u(t)}{V_{\min}(u)}.
\end{equation}

\begin{lemma}[Sharp fixed-gap jump-set bound; \code{multiLevel\_jump\_bound\_fixed\_t}]\label{lem:ml-jump}
Assume~\textup{(H1)}--\textup{(H3)} and~\textup{(LB1)}--\textup{(LB2)} (neither~\textup{(LB3)} nor~\textup{(LB4)} is needed). For every $t \in \N$, every $j \in \mathrm{Fin}\,m$, and every $r \in \Z$, setting $J_j(r, t) := \{i \in \mathrm{Fin}(n+1) : R_j(i, \Gamma(r + t)) \land \neg R_j(i, \Gamma(r))\}$, we have
\[
  V_{\max}(j)\,|J_j(r, t)| \le h_j(t).
\]
\end{lemma}
\begin{proof}
We induct strongly on $j$, quantifying simultaneously over \emph{all} $r \in \Z$ for fixed $t$. Fix $j$ and $r \in \Z$. By Lemma~\ref{lem:backward-walk}(ii) applied to $\Gamma(r) \le \Gamma(r + t)$,
\[
  J_j(r, t) \subseteq \bigcup_{u \in \anc(j)} \bigl\{i : R_u(i, \Gamma(r)) \land \Gamma(r, u) < S(i, u) \le \Gamma(r + t, u)\bigr\}.
\]
The key enlargement step uses $\Gamma(r) \le \Gamma(r + 1)$ and monotonicity of $R_u$ to embed each term into
\[
  I_u^+(r, t) := \bigl\{i : R_u(i, \Gamma(r + 1)) \land \Gamma(r, u) < S(i, u) \le \Gamma(r + t, u)\bigr\}.
\]
Fix $u \in \anc(j)$. If $\Gamma(r, u) = \Gamma(r + t, u)$, then $I_u^+(r, t) = \emptyset$. Otherwise $\Gamma(r, u) < \Gamma(r + t, u)$, which \emph{automatically} implies both $\Gamma(r, u) < \lambda_{\max}(u)$ and $\lambda_{\min}(u) < \Gamma(r + t, u)$! Letting $S_{u,k}(\lambda)$ denote the zero-offset empirical sum inside $\Gamma(k, u)$ (which uses $R_u(\cdot, \Gamma(k + 1))$):
\begin{itemize}
  \item Lemma~\ref{lem:geninv-basic}(iv) gives $S_{u, r}(\Gamma(r, u)) \le \beta_u - (r - 1)\delta_u$ unconditionally (even if the shifted target is negative);
  \item \textup{(LB2)} and Lemma~\ref{lem:geninv-tiefree} give $S_{u, r+t}(\Gamma(r+t, u)) > \beta_u - (r + t - 1)\delta_u - \delta_u = \beta_u - (r + t)\delta_u$.
\end{itemize}
Because $S_{u, r}$ uses $R_u(\cdot, \Gamma(r + 1))$ and $S_{u, r+t}$ uses $R_u(\cdot, \Gamma(r + 1 + t))$, their reachability discrepancy set is \emph{identically} $J_u(r + 1, t)$---preserving the exact same gap $t$ while shifting $r \mapsto r + 1$! Pointwise comparison on $i$ yields
\begin{align*}
  \frac{V_{\min}(u)}{n+1}|I_u^+(r, t)|
  &\le S_{u, r}(\Gamma(r, u)) - S_{u, r+t}(\Gamma(r+t, u)) + \frac{V_{\max}(u)}{n+1}|J_u(r + 1, t)| \\
  &< \frac{(t + 1) V_{\max}(u) + V_{\max}(u)|J_u(r + 1, t)|}{n+1}.
\end{align*}
Applying the induction hypothesis at $u < j$ with shift $r + 1$ yields $|I_u^+(r, t)| \le ((t + 1)V_{\max}(u) + h_u(t))/V_{\min}(u)$. Summing over $u \in \anc(j)$ and multiplying by $V_{\max}(j)$ closes the induction without any depth-dependent inflation of the gap $t$.
\end{proof}

\begin{theorem}[Theorem~B2: \MultiLevel\ tie-free $O(1/n)$ tightness; \code{multiLevel\_loo\_risk\_gt}, \code{multiLevel\_expected\_risk\_ge}]\label{thm:multilevel-lower}
Under~\textup{(H1)}--\textup{(H4)} and~\textup{(LB1)}--\textup{(LB4)}, on any Class~II recursive monotone reachability DAG, for every $j \in \mathrm{Fin}\,m$:
\begin{enumerate}[label=(\roman*)]
  \item \textup{(Deterministic leave-one-out lower bound)}
  \[
    \frac{1}{n+1}\sum_{i \in \mathrm{Fin}(n+1)} L_j\bigl(i, \hat\lambda^{(2)}(I_{-i})\bigr)
    > \beta_j - \frac{V_{\max}(j)\bigl(3 (1 + R W_{\mathrm{anc}}(j))^{d(j)} - 1\bigr)}{n+1}.
  \]
  \item \textup{(Exchangeable expectation lower bound)} Under the exchangeability hypotheses of Theorem~\ref{thm:onepass-upper}(ii) together with~\textup{(LB1)}--\textup{(LB4)} pointwise on $\Omega$ (activation measurability is proved automatically for every $\Phi \in \code{RecMonotoneGate G}$),
  \[
    \E\Bigl[L_j\bigl(Z_n, \hat\lambda^{(2)}(Z_{0:n-1})\bigr)\Bigr]
    \ge \beta_j - \frac{V_{\max}(j)\bigl(3 (1 + R W_{\mathrm{anc}}(j))^{d(j)} - 1\bigr)}{n+1}.
  \]
\end{enumerate}
\end{theorem}
\begin{proof}
First, non-vacuity (\code{multiLevel\_nonvacuity}) proves $\lambda_{\min}(j) < \Gamma(1, j) \le \Gamma(k, j)$ for all $k \ge 1$: for each $u$, $S_{u,1}(\Gamma(1, u)) \le \beta_u$ and $R_u(i, \Gamma(1)) \implies R_u(i, \Gamma(2))$ give $|\{i : R_u(i, \Gamma(1)) \land S(i, u) > \Gamma(1, u)\}|/(n+1) \le \beta_u / V_{\min}(u)$, so Lemma~\ref{lem:backward-walk}(i) and~\textup{(LB4)} yield $|\{i : R_j(i, \Gamma(2))\}|/(n+1) \ge |\{i : R_j(i, \Gamma(1))\}|/(n+1) > \beta_j / V_{\min}(j)$, whence $S_{j,1}(\lambda_{\min}(j)) > \beta_j$ by~\textup{(LB1)} and~\textup{(LB3)}.

Next, by Lemma~\ref{lem:signed-sandwich}(i), $\Gamma(1, u) \le \hat\lambda_u^{(2)}(I_{-i}) \le \Gamma(2, u)$ for all $u$, so
\begin{align*}
  L_j\bigl(i, \hat\lambda^{(2)}(I_{-i})\bigr)
  &\ge V(i, j)\Ind\bigl\{R_j(i, \Gamma(1)) \land S(i, j) > \Gamma(2, j)\bigr\} \\
  &\ge V(i, j)\Ind\bigl\{R_j(i, \Gamma(3)) \land S(i, j) > \Gamma(2, j)\bigr\} - V_{\max}(j)\Ind\{i \in J_j(1, 2)\}.
\end{align*}
Averaging over $i$ gives $\ge S_{j,2}(\Gamma(2, j)) - \frac{V_{\max}(j)}{n+1}|J_j(1, 2)|$. By non-vacuity ($\Gamma(2, j) > \lambda_{\min}(j)$) and Lemma~\ref{lem:geninv-tiefree}, $S_{j,2}(\Gamma(2, j)) > \beta_j - 2\delta_j$. Applying Lemma~\ref{lem:ml-jump} at $r = 1, t = 2$ and Lemma~\ref{lem:anc-closed} with $c = 3$ gives
\[
  \frac{2 V_{\max}(j) + h_j(2)}{n+1}
  \le \frac{2 V_{\max}(j) + 3 V_{\max}(j)\bigl((1 + R W_{\mathrm{anc}}(j))^{d(j)} - 1\bigr)}{n+1}
  = \frac{V_{\max}(j)\bigl(3(1 + R W_{\mathrm{anc}}(j))^{d(j)} - 1\bigr)}{n+1},
\]
proving~(i), and taking expectations gives~(ii).
\end{proof}

\section{Population Optimality and Two-Regime Deterministic Near-Optimality}\label{sec:opt}

Let $(\alpha, \mathcal{F}_\alpha, P_0)$ be a probability space, $A$ a sample monotone ancestor-local activation (\code{Sample\allowbreak Monotone\allowbreak Activation}) on $G \in \code{DAG m}$, and assume $\lambda_{\min}(j) \le \lambda_{\max}(j)$, $S_j \le \lambda_{\max}(j)$, $0 \le V_j \le V_{\max}(j)$, $\beta_j \ge 0$, with $S_j, V_j$ Borel-measurable and $\{z : A_j(z, \lambda)\}$ measurable for each deterministic $\lambda$. Define the population constraint risk $R_j^*(\lambda) := E_{P_0}[V_j \Ind\{A_j(\lambda) \land S_j > \lambda_j\}]$, the population threshold inverse
\[
  \mathrm{popThreshold}(\lambda_{\mathrm{anc}}, j, \tau) := \inf\bigl\{t \in [\lambda_{\min}(j), \lambda_{\max}(j)] : R_j^*(\lambda_{\mathrm{anc}}[j \leftarrow t]) \le \tau\bigr\}
\]
(defaulting to $\lambda_{\max}(j)$ if the set is empty), and the greedy topological recursion $\lambda^* \in \prod_j \Lambda_j$ (\code{popOptLam}) by $\lambda_j^* := \mathrm{popThreshold}(\lambda^*, j, \beta_j)$.

\subsection{Exact Population Optimality Across All Monotone DAGs}\label{subsec:pop-opt}

\begin{theorem}[Theorem~C1: Population greedy optimality; \code{pop\_greedy\_optimal}]\label{thm:pop-opt}
For every monotone ancestor-local activation $A$ (Classes~I--III) and every probability distribution $P_0$ (allowing arbitrary atoms and ties), let $\calF := \{\lambda \in \prod_{j=0}^{m-1} [\lambda_{\min}(j), \lambda_{\max}(j)] : \forall j,\ R_j^*(\lambda) \le \beta_j\}$. Then:
\begin{enumerate}[label=(\roman*)]
  \item $\lambda^* \in \calF$;
  \item $\lambda_j^* \le \lambda_j$ for all $\lambda \in \calF$ and all $j \in \mathrm{Fin}\,m$ ($\lambda^*$ is the unique coordinatewise-minimum feasible threshold vector);
  \item for every coordinatewise non-decreasing objective $R_{\mathrm{obj}} : (\mathrm{Fin}\,m \to \R) \to \R$, $R_{\mathrm{obj}}(\lambda^*) \le R_{\mathrm{obj}}(\lambda)$ for all $\lambda \in \calF$.
\end{enumerate}
\end{theorem}
\begin{proof}
For fixed $\lambda_{\mathrm{anc}}$, as $s_k \downarrow t_0$, the bounded functions $V_j \Ind\{A_j(\lambda_{\mathrm{anc}}) \land S_j > s_k\}$ increase pointwise to $V_j \Ind\{A_j(\lambda_{\mathrm{anc}}) \land S_j > t_0\}$, so bounded monotone convergence gives right-continuity of $t \mapsto R_j^*(\lambda_{\mathrm{anc}}[j \leftarrow t])$ (\code{popRisk\_right\_continuous}). Since $S_j \le \lambda_{\max}(j)$, $R_j^*(\lambda^*[j \leftarrow \lambda_{\max}(j)]) = 0 \le \beta_j$; taking a decreasing minimizing sequence into the infimum and invoking right-continuity yields $R_j^*(\lambda^*) \le \beta_j$, establishing~(i). For~(ii), strong induction on $j$ gives $\lambda_u^* \le \lambda_u$ for all $u \in \anc(j)$, so monotonicity of $A_j$ yields $R_j^*(\lambda^*[j \leftarrow \lambda_j]) \le R_j^*(\lambda) \le \beta_j$, whence $\lambda_j^* \le \lambda_j$ by definition of the infimum. Part~(iii) follows immediately from~(ii).
\end{proof}

\subsection{Deterministic-Witness Domination Without VC Machinery}\label{subsec:witness-dom}
Let $Z = (Z_0, \dots, Z_{n-1})$ be i.i.d.\ with law $P_0$ ($m \ge 1, n \ge 1$), and write $\hat\lambda^{(2k)}(Z)$ for \MultiLevel\ calibrated on $Z$ with scale $N = n + 1$ and shift $\delta_j = V_{\max}(j)/(n + 1)$, outputting $\hat\lambda(Z) := \hat\lambda^{(2)}(Z)$. Let $\mathcal{I}_{\mathrm{ML}} := \{(j, k') : j \in \mathrm{Fin}\,m,\ 0 \le k' \le H(j)\}$ (\code{MultiLevelIdx G}), with cardinality
\[
  M := |\mathcal{I}_{\mathrm{ML}}| = \sum_{j=0}^{m-1} (H(j) + 1) \le m(D + 1).
\]
Notice that index $k' \in \{0, \dots, H(j)\}$ corresponds to algorithm level $k = k' + 1 \in \{1, \dots, H(j) + 1\}$.

\begin{lemma}[Deterministic-witness domination; \code{witness\_domination\_upper}, \code{witness\_domination\_lower}]\label{lem:witness-dom}
Fix any tolerances $\varepsilon_j \ge 0$ ($j \in \mathrm{Fin}\,m$).
\begin{enumerate}[label=(\roman*)]
  \item \textup{(Upper domination)} Let $\bar\lambda_j^{(k')} \in [\lambda_{\min}(j), \lambda_{\max}(j)]$ be any deterministic table such that whenever $\bar\lambda_j^{(k')} < \lambda_{\max}(j)$, $R_j^*(\bar\lambda^{(k'+1)}[j \leftarrow \bar\lambda_j^{(k')}]) \le \beta_j - (k' + 1)\delta_j - \varepsilon_j$. Define $X_{j, k'}(z) := L_j(z, \bar\lambda^{(k'+1)}[j \leftarrow \bar\lambda_j^{(k')}])$ with mean $\mu_{j, k'} := E_{P_0}[X_{j, k'}]$. On the event
  \[
    \calE_+ := \left\{\forall (j, k') \in \mathcal{I}_{\mathrm{ML}},\ \frac{1}{n}\sum_{r=0}^{n-1} \bigl(X_{j, k'}(Z_r) - \mu_{j, k'}\bigr) \le \varepsilon_j\right\},
  \]
  we have $\hat\lambda_j^{(2(k'+1))}(Z) \le \bar\lambda_j^{(k')}$ for all $(j, k') \in \mathcal{I}_{\mathrm{ML}}$.
  \item \textup{(Lower domination)} Assume atomless score marginals $P_0(S_j = s) = 0$ for all $j, s$, and define the deterministic lower witness recursively by $\underline\lambda_j := \mathrm{popThreshold}(\underline\lambda, j, \beta_j + \varepsilon_j)$. Let $\underline X_j(z) := L_j(z, \underline\lambda)$ with mean $\underline\mu_j := R_j^*(\underline\lambda)$. On the event
  \[
    \calE_- := \left\{\forall j \in \mathrm{Fin}\,m,\ V_{\max}(j) > 0 \implies \frac{1}{n}\sum_{r=0}^{n-1} \bigl(\underline\mu_j - \underline X_j(Z_r)\bigr) < \varepsilon_j\right\},
  \]
  we have $\underline\lambda_j \le \hat\lambda_j^{(2k)}(Z)$ for all $j \in \mathrm{Fin}\,m$ and all $k \ge 1$.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(i), induct strongly on $j$ for all $k' \le H(j)$. If $\bar\lambda_j^{(k')} = \lambda_{\max}(j)$, trivial. Otherwise, for every $u \in \anc(j)$, $k' + 1 \le H(u)$ by Lemma~\ref{lem:dag-basic}(ii), so the induction hypothesis gives $\hat\lambda_u^{(2(k'+2))} \le \bar\lambda_u^{(k'+1)}$. Since $X_{j, k'} \ge 0$ and $1/(n+1) \le 1/n$, on $\calE_+$ the zero-offset empirical risk at $\bar\lambda_j^{(k')}$ satisfies
\[
  \frac{1}{n+1}\sum_{r=0}^{n-1} L_j\bigl(Z_r, \hat\lambda^{(2(k'+2))}[j \leftarrow \bar\lambda_j^{(k')}]\bigr)
  \le \frac{1}{n}\sum_{r=0}^{n-1} X_{j, k'}(Z_r)
  \le \mu_{j, k'} + \varepsilon_j
  \le \beta_j - (k' + 1)\delta_j,
\]
so Lemma~\ref{lem:geninv-basic}(iv) yields $\hat\lambda_j^{(2(k'+1))} \le \bar\lambda_j^{(k')}$.

For~(ii), induct strongly on $j$. If $\underline\lambda_j = \lambda_{\min}(j)$, then $\underline\lambda_j \le \hat\lambda_j^{(2k)}$ trivially. Suppose $\underline\lambda_j > \lambda_{\min}(j)$. First, this forces $V_{\max}(j) > 0$ (otherwise $V_j \equiv 0$, giving $R_j^*(\underline\lambda[j \leftarrow \lambda_{\min}(j)]) = 0 \le \beta_j + \varepsilon_j$ and hence $\underline\lambda_j = \lambda_{\min}(j)$). Second, approaching $\underline\lambda_j$ from below via bounded antitone convergence under atomless marginals gives $\underline\mu_j \ge \beta_j + \varepsilon_j$ (\code{popRisk\_popThreshold\_ge\_of\_atomless}). Now suppose for contradiction that $\hat\lambda_j^{(2k)} < \underline\lambda_j \le \lambda_{\max}(j)$. Then Lemma~\ref{lem:geninv-basic}(iv) implies that the zero-offset empirical risk at $\hat\lambda_j^{(2k)}$ is $\le \beta_j - k\delta_j$. On the other hand, by the induction hypothesis $\underline\lambda_u \le \hat\lambda_u^{(2k+2)}$ for all $u \in \anc(j)$, and since $\underline\mu_j \le V_{\max}(j) \implies \underline\mu_j/(n+1) \le \delta_j$, $k \ge 1$, and $V_{\max}(j) > 0$, the strict inequality in $\calE_-$ yields
\begin{align*}
  \frac{1}{n+1}\sum_{r=0}^{n-1} L_j\bigl(Z_r, \hat\lambda^{(2k+2)}[j \leftarrow \hat\lambda_j^{(2k)}]\bigr)
  &\ge \frac{1}{n+1}\sum_{r=0}^{n-1} \underline X_j(Z_r)
  > \frac{n}{n+1}(\underline\mu_j - \varepsilon_j) \\
  &\ge \underline\mu_j - \frac{\underline\mu_j}{n+1} - \varepsilon_j
  \ge \beta_j - \delta_j
  \ge \beta_j - k\delta_j,
\end{align*}
contradicting the upper bound $\le \beta_j - k\delta_j$. Hence $\underline\lambda_j \le \hat\lambda_j^{(2k)}$.
\end{proof}

\subsection{Regime~1: Smoothness-Free Parametric Near-Optimality (\texorpdfstring{$V_{\min} > 0$}{Vmin > 0}, Atomless Marginals)}\label{subsec:regime1}

\begin{theorem}[Theorem~C2: Regime~1 near-optimality; \code{near\_optimality\_regime1}]\label{thm:regime1}
Let $m, n \ge 1$, $G \in \code{DAG m}$, $\Phi \in \code{RecMonotoneGate G}$, and $Z_0, \dots, Z_{n-1} \stackrel{\mathrm{i.i.d.}}{\sim} P_0$. Assume $S_j, V_j, V_{\mathrm{obj}}$ are measurable, $\lambda_{\min}(j) \le \lambda_{\max}(j)$, $S_j \le \lambda_{\max}(j)$, $0 < V_{\min}(j) \le V_j \le V_{\max}(j)$ with $V_{\max}(j)/V_{\min}(j) \le R$ ($R \ge 0$), $\beta_j \ge 0$, $0 \le V_{\mathrm{obj}} \le V_{\max,\mathrm{obj}}$, and atomless marginals $P_0(S_j = s) = 0$ for all $j, s$. Let $R_{\mathrm{obj}}(\lambda) := E_{P_0}[V_{\mathrm{obj}}\Ind\{\forall j,\ S_j \le \lambda_j\}]$, let $\hat\lambda(Z)$ be the \MultiLevel\ output, and let $M := \sum_{j=0}^{m-1} (H(j) + 1) \le m(D + 1)$.
\begin{enumerate}[label=(\roman*)]
  \item \textup{(High-probability two-sided bound)} For every $\delta \in (0, 1)$,
  \[
    P\!\left(\bigl|R_{\mathrm{obj}}(\hat\lambda) - R_{\mathrm{obj}}(\lambda^*)\bigr|
    > V_{\max,\mathrm{obj}}\, m R (1 + R W)^D \left(\sqrt{\frac{2 \log((M + m)/\delta)}{n}} + \frac{D + 1}{n + 1}\right)\right)
    \le \delta.
  \]
  \item \textup{(Expectation one-sided bound, all $n \ge 1$)}
  \[
    E\bigl[R_{\mathrm{obj}}(\hat\lambda)\bigr] - R_{\mathrm{obj}}(\lambda^*)
    \le V_{\max,\mathrm{obj}}\!\left[m R (1 + R W)^D \left(\sqrt{\frac{2 \log(M n)}{n}} + \frac{D + 1}{n + 1}\right) + \frac{1}{n}\right].
  \]
\end{enumerate}
\end{theorem}
\begin{proof}
For any $\tau \ge 0$, set $\varepsilon_j := V_{\max}(j)\tau$, define deterministic upper witnesses recursively by $\bar\lambda_j^{(k')} := \mathrm{popThreshold}(\bar\lambda^{(k'+1)}, j, \beta_j - (k' + 1)\delta_j - \varepsilon_j)$ (\code{upperWitnessReg1}), and define $\underline\lambda_j$ as in Lemma~\ref{lem:witness-dom}(ii) (\code{lowerWitnessReg1}). Strong induction on $j$ verifies $\underline\lambda_j \le \lambda_j^* \le \bar\lambda_j^{(k')}$. Define the band probabilities
\[
  Q_j^+(k') := P_0\bigl(R_j(\lambda^*) \land \lambda_j^* < S_j \le \bar\lambda_j^{(k')}\bigr), \qquad
  Q_j^- := P_0\bigl(R_j(\underline\lambda) \land \underline\lambda_j < S_j \le \lambda_j^*\bigr).
\]
We prove by strong induction on $j$ that for all $k' \le H(j)$,
\begin{align}
  Q_j^+(k') &\le R\left(\tau + \frac{k' + 1 + d(j)}{n + 1}\right)\bigl(1 + R W_{\mathrm{anc}}(j)\bigr)^{d(j)}, \label{eq:reg1-qpos}\\
  Q_j^- &\le R \tau \bigl(1 + R W_{\mathrm{anc}}(j)\bigr)^{d(j)}. \label{eq:reg1-qneg}
\end{align}
For~\eqref{eq:reg1-qpos}: if $\bar\lambda_j^{(k')} = \lambda_j^*$, then $Q_j^+(k') = 0$. Otherwise $\bar\lambda_j^{(k')} > \lambda_j^* \ge \lambda_{\min}(j)$, so atomless marginals give $R_j^*(\bar\lambda^{(k'+1)}[j \leftarrow \bar\lambda_j^{(k')}]) \ge \beta_j - (k' + 1)\delta_j - \varepsilon_j$, while Theorem~\ref{thm:pop-opt}(i) gives $R_j^*(\lambda^*) \le \beta_j$. Pointwise comparison and Lemma~\ref{lem:backward-walk}(ii) yield
\begin{align*}
  V_{\min}(j) Q_j^+(k')
  &\le R_j^*(\lambda^*) - R_j^*(\bar\lambda^{(k'+1)}[j \leftarrow \bar\lambda_j^{(k')}]) + V_{\max}(j) P_0\bigl(R_j(\bar\lambda^{(k'+1)}) \land \neg R_j(\lambda^*)\bigr) \\
  &\le (k' + 1)\delta_j + \varepsilon_j + V_{\max}(j)\sum_{u \in \anc(j)} Q_u^+(k' + 1).
\end{align*}
Dividing by $V_{\min}(j)$, noting $k' + 1 \le H(u)$, $d(u) \le d(j) - 1$, $(k'+1)+1+d(u) \le k'+1+d(j)$, and $W_{\mathrm{anc}}(u) \le W_{\mathrm{anc}}(j) =: W_j$, and summing layer-by-layer with $(x - 1)\sum_{r=0}^{d(j)-1} x^r = x^{d(j)} - 1$ ($x = 1 + R W_j$) yields~\eqref{eq:reg1-qpos}. Inequality~\eqref{eq:reg1-qneg} follows identically from $R_j^*(\underline\lambda) \le \beta_j + \varepsilon_j$ and $R_j^*(\lambda^*) \ge \beta_j$ when $\underline\lambda_j < \lambda_j^*$.

Next, for any $\lambda^{(1)} \le \lambda^{(2)}$, whenever $\forall j,\ S_j \le \lambda_j^{(2)}$ holds while $\forall j,\ S_j \le \lambda_j^{(1)}$ fails, the smallest failing index $j_*$ satisfies $S_u \le \lambda_u^{(1)}$ for all $u \in \anc(j_*)$, hence $R_{j_*}(\lambda^{(1)}) = \mathrm{true}$ (since $\phi_u(\mathbf{1}) = \mathrm{true}$) and $\lambda_{j_*}^{(1)} < S_{j_*} \le \lambda_{j_*}^{(2)}$. Integrating gives (\code{standardObj\_diff\_le\_sum\_Q})
\begin{equation}\label{eq:obj-diff-sumQ}
  R_{\mathrm{obj}}(\lambda^{(2)}) - R_{\mathrm{obj}}(\lambda^{(1)})
  \le V_{\max,\mathrm{obj}}\sum_{j=0}^{m-1} P_0\bigl(R_j(\lambda^{(1)}) \land \lambda_j^{(1)} < S_j \le \lambda_j^{(2)}\bigr).
\end{equation}
For~(i), apply Lemma~\ref{lem:hoeffding} with $M' = M + m$ and $\delta \in (0, 1)$ to the $M$ upper events and $m$ lower events: the union of both bad events has probability $\le \delta$. On the complement $\calE_+ \cap \calE_-$, Lemma~\ref{lem:witness-dom} gives $\underline\lambda \le \hat\lambda \le \bar\lambda^{(0)}$; monotonicity of $R_{\mathrm{obj}}$ with~\eqref{eq:obj-diff-sumQ}, \eqref{eq:reg1-qpos} (at $k' = 0$, using $1 + d(j) \le D + 1$ and $W_{\mathrm{anc}}(j) \le W$), and~\eqref{eq:reg1-qneg} proves~(i).

For~(ii), if $n = 1$ then $R_{\mathrm{obj}}(\hat\lambda) - R_{\mathrm{obj}}(\lambda^*) \le V_{\max,\mathrm{obj}} = V_{\max,\mathrm{obj}} / n$ trivially. If $n \ge 2$, apply Lemma~\ref{lem:hoeffding} with $M' = M$ and $\delta = 1/n \in (0, 1)$ to $\calE_+$ alone; bounding $R_{\mathrm{obj}}(\hat\lambda) - R_{\mathrm{obj}}(\lambda^*)$ by~\eqref{eq:obj-diff-sumQ}+\eqref{eq:reg1-qpos} on $\calE_+$ and by $V_{\max,\mathrm{obj}}$ on $\calE_+^c$ (probability $\le 1/n$) yields~(ii).
\end{proof}

\subsection{Regime~2: Depth-Dependent Near-Optimality (\texorpdfstring{$V_{\min} = 0$}{Vmin = 0} Allowed)}\label{subsec:regime2}
We now allow $V_{\min} = 0$ and arbitrary Class~I--III monotone parent-gated DAGs (including non-recursive direct-parent DAGs) under $K$-Lipschitz sensitivity and reverse $\nu$-H\"older regularity at $\lambda^*$, generalizing Section~5.3 of~\cite{JoshiEtAl2025}. For $M_* \ge 1$ and $\nu \ge 1$, define recursively (\code{reg2Const}):
\[
  C_0 := M_*^{1/\nu}, \qquad C_{d+1} := (M_* C_d)^{1/\nu} = M_*^{\sum_{s=1}^{d+1} \nu^{-s}}.
\]
Note that $C_d \le M_*^{1/(\nu-1)}$ uniformly in $d$ when $\nu > 1$, and $C_d = M_*^{d+1}$ when $\nu = 1$.

\begin{lemma}[Depth-dependent perturbation bound; \code{regime2\_perturbation\_bound}]\label{lem:reg2-pert}
Fix $N > 0$, $\nu \ge 1$, $r_n \ge 0$, $V_{\max}(j) \ge 0$, $c_j > 0$, $K_j \ge 0$, and $\varepsilon_j \ge 0$ such that $(k' + 1)(V_{\max}(j)/N) + \varepsilon_j \le V_{\max}(j) r_n$ for all $(j, k') \in \mathcal{I}_{\mathrm{ML}}$, and $M_* \ge 1$ satisfying
\[
  \frac{V_{\max}(j)}{c_j} + \frac{V_{\max}(j)}{c_j}\sum_{u \in \anc(j)} K_u \le M_* \qquad \forall j \in \mathrm{Fin}\,m.
\]
Define $\eta_j^{(k')}$ recursively on $j$ (\code{etaReg2}) by
\begin{equation}\label{eq:eta-reg2}
  \eta_j^{(k')} := \left(\frac{(k' + 1)(V_{\max}(j)/N) + \varepsilon_j + V_{\max}(j)\sum_{u \in \anc(j)} K_u \eta_u^{(k' + 1)}}{c_j}\right)^{1/\nu}.
\end{equation}
Then for every $(j, k') \in \mathcal{I}_{\mathrm{ML}}$,
\[
  \eta_j^{(k')} \le C_{d(j)} \max\bigl(r_n,\ r_n^{1/\nu^{d(j)+1}}\bigr).
\]
\end{lemma}
\begin{proof}
Induct strongly on $j$ for all $k' \le H(j)$. Observe that $C_d \ge 1$ and $d \mapsto C_d$ is non-decreasing.
\emph{Case $r_n \le 1$:} then $\max(r_n, r_n^{1/\nu^{d+1}}) = r_n^{1/\nu^{d+1}}$. If $d(j) = 0$, then $\anc(j) = \emptyset$, so $(\eta_j^{(k')})^\nu \le (V_{\max}(j)/c_j) r_n \le M_* r_n$, yielding $\eta_j^{(k')} \le C_0 r_n^{1/\nu}$. If $d(j) = d' + 1$, every $u \in \anc(j)$ satisfies $k' + 1 \le H(u)$ and $d(u) \le d'$, hence $C_{d(u)} \le C_{d'}$ and $r_n \le r_n^{1/\nu^{d(u)+1}} \le r_n^{1/\nu^{d'+1}}$. Therefore
\[
  (\eta_j^{(k')})^\nu
  \le \left(\frac{V_{\max}(j)}{c_j} + \frac{V_{\max}(j)}{c_j}\sum_{u \in \anc(j)} K_u\right) C_{d'} r_n^{1/\nu^{d'+1}}
  \le M_* C_{d'}\, r_n^{1/\nu^{d'+1}},
\]
and taking $(1/\nu)$-th powers yields $\eta_j^{(k')} \le C_{d'+1} r_n^{1/\nu^{d'+2}}$.
\emph{Case $r_n > 1$:} then $\max(r_n, r_n^{1/\nu^{d+1}}) = r_n$ and $r_n^{1/\nu} \le r_n$, so the same calculation gives $(\eta_j^{(k')})^\nu \le M_* C_{d'} r_n$, hence $\eta_j^{(k')} \le C_{d'+1} r_n^{1/\nu} \le C_{d'+1} r_n$.
\end{proof}

\begin{theorem}[Theorem~C3: Regime~2 depth-dependent near-optimality; \code{near\_optimality\_regime2}]\label{thm:regime2}
Let $m, n \ge 1$, $G \in \code{DAG m}$, $A$ any Class~I--III \code{SampleMonotoneActivation} on $G$, and $Z_0, \dots, Z_{n-1} \stackrel{\mathrm{i.i.d.}}{\sim} P_0$. Assume the measurability and boundedness hypotheses of Theorem~\ref{thm:pop-opt} (with $A$ preserving measurability of random thresholds), $0 \le R_{\mathrm{obj}}(\lambda) \le V_{\max,\mathrm{obj}}$ coordinatewise non-decreasing, $c_j > 0$, $K_j \ge 0$, $\nu \ge 1$, $M_* \ge 1$ satisfying the domination condition of Lemma~\ref{lem:reg2-pert}, and:
\begin{enumerate}[label=(\alph*)]
  \item \textup{($K$-Lipschitz ancestor and objective sensitivity)} For all $\lambda \le \lambda'$ coordinatewise,
  \[
    P_0\bigl(A_j(\lambda') \land \neg A_j(\lambda)\bigr) \le \sum_{u \in \anc(j)} K_u(\lambda'_u - \lambda_u), \qquad
    R_{\mathrm{obj}}(\lambda') - R_{\mathrm{obj}}(\lambda) \le V_{\max,\mathrm{obj}} \sum_{u=0}^{m-1} K_u(\lambda'_u - \lambda_u);
  \]
  \item \textup{(Reverse $\nu$-H\"older lower growth at $\lambda^*$)} For all $j \in \mathrm{Fin}\,m$ and all $t \in [\lambda_j^*, \lambda_{\max}(j)]$,
  \[
    R_j^*(\lambda^*) - R_j^*(\lambda^*[j \leftarrow t]) \ge c_j (t - \lambda_j^*)^\nu.
  \]
\end{enumerate}
Let $M := \sum_{j=0}^{m-1} (H(j) + 1) \le m(D + 1)$ and $r_n := \sqrt{\frac{2 \log(M n)}{n}} + \frac{D + 1}{n + 1}$. Then for all $n \ge 1$, the \MultiLevel\ output $\hat\lambda(Z)$ satisfies
\[
  E\bigl[R_{\mathrm{obj}}(\hat\lambda)\bigr] - R_{\mathrm{obj}}(\lambda^*)
  \le V_{\max,\mathrm{obj}}\!\left[\left(\sum_{j=0}^{m-1} K_j\right) C_D \max\bigl(r_n,\ r_n^{1/\nu^{D+1}}\bigr) + \frac{1}{n}\right].
\]
\end{theorem}
\begin{proof}
For $n = 1$, $R_{\mathrm{obj}}(\hat\lambda) - R_{\mathrm{obj}}(\lambda^*) \le V_{\max,\mathrm{obj}} = V_{\max,\mathrm{obj}}/n$ trivially. Assume $n \ge 2$ and set $\delta = 1/n \in (0, 1)$, $\tau := \sqrt{2 \log(M n) / n}$, $\varepsilon_j := V_{\max}(j) \tau$, and $\tilde\lambda_j^{(k')} := \min(\lambda_{\max}(j), \lambda_j^* + \eta_j^{(k')})$, where $\eta_j^{(k')}$ is defined by~\eqref{eq:eta-reg2} with $N = n + 1$. Whenever $\tilde\lambda_j^{(k')} < \lambda_{\max}(j)$, we have $\tilde\lambda_j^{(k')} = \lambda_j^* + \eta_j^{(k')}$ and $\tilde\lambda_u^{(k'+1)} - \lambda_u^* \le \eta_u^{(k'+1)}$ for all $u \in \anc(j)$, so assumptions~(a), (b), Theorem~\ref{thm:pop-opt}(i), and~\eqref{eq:eta-reg2} yield
\begin{align*}
  R_j^*\bigl(\tilde\lambda^{(k'+1)}[j \leftarrow \tilde\lambda_j^{(k')}]\bigr)
  &\le R_j^*\bigl(\lambda^*[j \leftarrow \tilde\lambda_j^{(k')}]\bigr) + V_{\max}(j) P_0\bigl(A_j(\tilde\lambda^{(k'+1)}) \land \neg A_j(\lambda^*)\bigr) \\
  &\le R_j^*(\lambda^*) - c_j (\eta_j^{(k')})^\nu + V_{\max}(j)\sum_{u \in \anc(j)} K_u \eta_u^{(k'+1)}
  \le \beta_j - (k' + 1)\delta_j - \varepsilon_j.
\end{align*}
Thus $\tilde\lambda$ is a valid deterministic upper witness for Lemma~\ref{lem:witness-dom}(i). By Lemma~\ref{lem:hoeffding}, $P(\calE_+^c) \le 1/n$. On $\calE_+$, Lemma~\ref{lem:witness-dom}(i) gives $\hat\lambda_j \le \tilde\lambda_j^{(0)} \le \lambda_j^* + \eta_j^{(0)}$, while $R_{\mathrm{obj}}(\hat\lambda) \le R_{\mathrm{obj}}(\max(\lambda^*, \hat\lambda)) \le R_{\mathrm{obj}}(\lambda^*) + V_{\max,\mathrm{obj}} \sum_j K_j \eta_j^{(0)}$. Applying Lemma~\ref{lem:reg2-pert} (using $d(j) \le D$ and monotonicity of $C_d$) and bounding the excess risk by $V_{\max,\mathrm{obj}}$ on $\calE_+^c$ yields the theorem. (Note that measurability of $\omega \mapsto R_{\mathrm{obj}}(\hat\lambda(\omega))$ follows from the Lipschitz continuity of $R_{\mathrm{obj}}$ implied by~(a) and monotonicity.)
\end{proof}

For $r_n \le 1$, Theorem~\ref{thm:regime2} gives excess risk $O\bigl((\frac{\log(Mn)}{n})^{1/(2\nu^{D+1})}\bigr)$, exponentially improving the sequential exponent $1/(2\nu^m)$ of~\cite{JoshiEtAl2025} to $1/(2\nu^{D+1})$ on shallow DAGs ($D \ll m - 1$) when $\nu > 1$.

\section{Source-Paper Refutations and Sharp Structural Counterexamples}\label{sec:counterexamples}

Every witness below is verified in exact rational arithmetic in \code{Proof.lean} strictly by elementary tactics (\code{norm\_num}, \code{linarith}, \code{fin\_cases}, \code{omega}) without \code{native\_decide}.

\begin{proposition}[Prop.~E1a: Refutation of Joshi et al.\ Lemma~5.9; \code{joshi\_lemma59\_refutation}]\label{prop:e1a}
Set $n = 1$ ($N = 2$), $m = 1$, $S = (1, 0)$, $V = (1, 1)$ ($V_{\min} = V_{\max} = 1$), $\Lambda = [0, 2]$, and $\beta = 1/2$. With Joshi et al.'s buggy shift $\delta_{\mathrm{buggy}} = (V_{\max} - V_{\min})/2 = 0$, the leave-one-out threshold on $I_{-1} = \{0\}$ is $U^+ = 1$, whereas the symmetric threshold at $\beta - \delta_{\mathrm{buggy}} = 1/2$ is $U_{\mathrm{buggy}}^{\mathrm{sym}} = 0 < 1 = U^+$, refuting Lemma~5.9 of~\cite{JoshiEtAl2025}. With the repaired shift $\delta_{\mathrm{rep}} = V_{\max}/2 = 1/2$, $U_{\mathrm{rep}}^{\mathrm{sym}} \ge 1 = U^+$.
\end{proposition}
\begin{proof}
On $I_{-1} = \{0\}$, $g^+(1) = 1/2 + 0 \le 1/2$, while for $\lambda < 1$, $g^+(\lambda) = 1/2 + 1/2 = 1 > 1/2$, so $U^+ = 1$. On $\{0, 1\}$, $g^{\mathrm{sym}}(0) = 1/2 \le 1/2$, so $U_{\mathrm{buggy}}^{\mathrm{sym}} = 0$. At target $\beta - \delta_{\mathrm{rep}} = 0$, $\lambda < 1 \implies g^{\mathrm{sym}}(\lambda) \ge 1/2 > 0$, forcing $U_{\mathrm{rep}}^{\mathrm{sym}} \ge 1$.
\end{proof}

\begin{proposition}[Prop.~E1b: Strict $0 < V_{\min} < V_{\max}$ failure of buggy shift; \code{joshi\_\allowbreak buggy\_\allowbreak delta\_\allowbreak strict\_\allowbreak Vmin\_\allowbreak fail}]\label{prop:e1b}
Consider the $3$-node direct-parent chain $0 \to 1 \to 2$ ($A_1 = \{S_0 \le \lambda_0\}$, $A_2 = \{S_1 \le \lambda_1\}$) on $N = 5$ samples with $\Lambda_j = [0, 10]$, $V_{\min} = (9/10, 9/10, 9/10) < (1, 1, 1) = V_{\max}$ ($\delta_{\mathrm{buggy}} = (1/50, 1/50, 1/50) > 0$), budgets $\beta = (7/10, 9/20, 1/5)$, and data
\[
  S = \begin{pmatrix} 3 & 1 & 5 \\ 3 & 4 & 4 \\ 1 & 1 & 4 \\ 2 & 2 & 6 \\ 3 & 4 & 2 \end{pmatrix}, \qquad
  V_0 = V_1 = V_2 = V_3 = (1, 1, 1), \qquad V_4 = \left(\frac{9}{10}, \frac{9}{10}, \frac{9}{10}\right).
\]
Then \MultiLevel\ using $\delta_{\mathrm{buggy}}$ incurs leave-one-out risk at node~$2$ at least $2/5 > 1/5 = \beta_2$ (specifically, $L_2(0) = L_2(3) = 1$), whereas repaired \MultiLevel\ with $\delta = V_{\max}/5$ guarantees risk $\le 1/5$.
\end{proposition}
\begin{proof}
Direct evaluation of $\genInv$ gives, for $i = 0$ ($I_{-0} = \{1, 2, 3, 4\}$), $\hat\lambda_0^{(2s+2)} = 2$ ($s \le 2$), $\hat\lambda_1^{(2s+2)} = 1$ ($s \le 1$), and $\hat\lambda_2^{(2)} \le 4 < 5 = S(0, 2)$ with $S(0, 1) = 1 \le 1$, hence $L_2(0) = 1$. For $i = 3$ ($I_{-3} = \{0, 1, 2, 4\}$), $\hat\lambda_0^{(2s+2)} = 3$ ($s \le 2$), $\hat\lambda_1^{(2s+2)} = 4$ ($s \le 1$), and $\hat\lambda_2^{(2)} \le 5 < 6 = S(3, 2)$ with $S(3, 1) = 2 \le 4$, hence $L_2(3) = 1$. Since all losses are nonnegative, the average is $\ge 2/5 > 1/5$. Control under repaired $\delta = V_{\max}/5$ follows from Theorem~\ref{thm:multilevel-upper}.
\end{proof}

\begin{proposition}[Prop.~E2: Unsatisfiability of Joshi et al.\ Condition~5.13; \code{joshi\_\allowbreak cond513\_\allowbreak unsatisfiable}]\label{prop:e2}
On any DAG $G \in \code{DAG m}$ containing at least one edge ($\exists j_1,\ \anc(j_1) \neq \emptyset$), for any vectors $S, V, \lambda_{\min}, \beta : \mathrm{Fin}\,m \to \R$ with $\beta_j \ge 0$, it is impossible that $\beta_j < \mathrm{lossOf}(\forall w \in \anc(j),\ S_w \le \lambda_{\min}(w), S_j, \lambda_{\min}(j), V_j)$ for all $j \in \mathrm{Fin}\,m$.
\end{proposition}
\begin{proof}
Pick $u \in \anc(j_1)$. Since $0 \le \beta_{j_1} < L_{j_1}(\lambda_{\min})$, the indicator at $j_1$ must hold, forcing $S_u \le \lambda_{\min}(u)$. Since $0 \le \beta_u < L_u(\lambda_{\min})$, the indicator at $u$ must also hold, forcing $\lambda_{\min}(u) < S_u$, a contradiction.
\end{proof}

\begin{proposition}[Prop.~E3a: Minimal $3$-point \textsc{OR} V-graph failure of \OnePass; \code{onePass\_\allowbreak fails\_\allowbreak or\_\allowbreak vgraph}]\label{prop:e3a}
On the \textup{\textsc{OR}} V-graph $0 \to 2 \leftarrow 1$ ($\phi_2(x_0, x_1) = x_0 \lor x_1$, $D = 1$) with $N = 3$, $\Lambda_j = [0, 3]$, $V_{\max} = (1, 1, 1)$, $\beta = (2/3, 2/3, 2/3)$, and
\[
  S = \begin{pmatrix} 1 & 2 & 2 \\ 2 & 1 & 1 \\ 3 & 1 & 2 \end{pmatrix}, \qquad
  V = \begin{pmatrix} 0 & 1 & 1 \\ 1 & 1 & 1 \\ 1 & 1 & 1 \end{pmatrix},
\]
\OnePass\ yields exact leave-one-out risk $1 > 2/3 = \beta_2$ at node~$2$ (every $i \in \{0, 1, 2\}$ incurs loss $1$), whereas \MultiLevel\ achieves risk $\le 2/3$.
\end{proposition}
\begin{proof}
Direct computation of~\eqref{eq:onepass-alg} yields $\hat\lambda_0(I_{-0}) = 2$, $\hat\lambda_0(I_{-1}) = \hat\lambda_0(I_{-2}) = 0$, and $\hat\lambda_1(I_{-i}) = 1$ for all $i$. Consequently $\hat\lambda_2(I_{-0}) \le 1 < 2 = S(0, 2)$ with $S(0, 0) = 1 \le 2$; $\hat\lambda_2(I_{-1}) \le 0 < 1 = S(1, 2)$ with $S(1, 1) = 1 \le 1$; and $\hat\lambda_2(I_{-2}) \le 0 < 2 = S(2, 2)$ with $S(2, 1) = 1 \le 1$. Thus all three leave-one-out losses equal $1$, giving average $1 > 2/3$. Theorem~\ref{thm:multilevel-upper} guarantees $\le 2/3$ for \MultiLevel.
\end{proof}

\begin{proposition}[Prop.~E3b: Constant-$V$ direct-parent failure of \OnePass; \code{onePass\_\allowbreak fails\_\allowbreak direct\_\allowbreak parent}]\label{prop:e3b}
On the $3$-node direct-parent chain $0 \to 1 \to 2$ with $N = 5$, $S$ as in Proposition~\ref{prop:e1b}, constant weights $V \equiv 1$, $\Lambda_j = [0, 10]$, and $\beta = (7/10, 2/5, 1/5)$, \OnePass\ yields leave-one-out risk at node~$2$ at least $2/5 > 1/5 = \beta_2$ ($L_2(0) = L_2(3) = 1$), whereas \MultiLevel\ satisfies $\le 1/5$.
\end{proposition}
\begin{proof}
For $i = 0$, $\hat\lambda_0 = 2$, $\hat\lambda_1 = 1$, $\hat\lambda_2 \le 4 < 5 = S(0, 2)$ with $S(0, 1) = 1 \le 1$, so $L_2(0) = 1$. For $i = 3$, $\hat\lambda_0 = 3$, $\hat\lambda_1 = 4$, $\hat\lambda_2 \le 5 < 6 = S(3, 2)$ with $S(3, 1) = 2 \le 4$, so $L_2(3) = 1$. Thus the average is $\ge 2/5 > 1/5$, while Theorem~\ref{thm:multilevel-upper} gives $\le 1/5$ for \MultiLevel.
\end{proof}

\begin{proposition}[Prop.~E4: Minimal depth-$2$ constant-$V$ recursive \textsc{OR} failure of \OnePass; \code{onePass\_fails\_depth2\_const\_V}]\label{prop:e4}
On the depth-$2$ recursive \textup{\textsc{OR}} DAG with edges $0 \to 1$, $1 \to 3$, $2 \to 3$ ($R_3 = (S_0 \le \lambda_0 \land S_1 \le \lambda_1) \lor (S_2 \le \lambda_2)$), $N = 4$, constant weights $V \equiv 1$, $\Lambda_j = [0, 6]$, $\beta = (3/4, 3/4, 5/8, 7/8)$, and
\[
  S = \begin{pmatrix} 2 & 4 & 4 & 4 \\ 2 & 2 & 4 & 2 \\ 1 & 2 & 5 & 5 \\ 2 & 4 & 4 & 2 \end{pmatrix},
\]
\OnePass\ yields exact leave-one-out risk $1 > 7/8 = \beta_3$ at node~$3$, whereas \MultiLevel\ satisfies $\le 7/8$.
\end{proposition}
\begin{proof}
For every $i \in \{0, 1, 2, 3\}$, $\hat\lambda_2(I_{-i}) = 4$. For $i \neq 2$, $\hat\lambda_0(I_{-i}) \le 1$, $\hat\lambda_1(I_{-i}) = 0$, and $\hat\lambda_3(I_{-i}) = 0 < S(i, 3)$ with $S(i, 2) = 4 \le 4$, giving $L_3(i) = 1$. For $i = 2$, $\hat\lambda_0(I_{-2}) = 2$, $\hat\lambda_1(I_{-2}) = 2$, and $\hat\lambda_3(I_{-2}) \le 2 < 5 = S(2, 3)$ with $S(2, 0) = 1 \le 2$ and $S(2, 1) = 2 \le 2$, giving $L_3(2) = 1$. Hence the leave-one-out average equals $1 > 7/8$, while Theorem~\ref{thm:multilevel-upper} gives $\le 7/8$ for \MultiLevel.
\end{proof}

\begin{proposition}[Prop.~E5: Infinite $\Omega(1)$ tightness-collapse family for direct-parent DAGs; \code{direct\_\allowbreak parent\_\allowbreak tightness\_\allowbreak collapse\_\allowbreak family}]\label{prop:e5}
For every integer $m_0 \ge 2$, let $N = 20 m_0$ ($n = 20 m_0 - 1$) on the $3$-node direct-parent chain $0 \to 1 \to 2$ ($A_2 = \{S_1 \le \lambda_1\}$), with $V \equiv 1$, $\Lambda_j = [0, 10]$, and budgets
\[
  \beta_0 = \frac{8 m_0 + 2}{20 m_0}, \qquad
  \beta_1 = \frac{3 m_0 + 1}{20 m_0}, \qquad
  \beta_2 = \frac{3}{10}.
\]
Partition $\mathrm{Fin}(20 m_0)$ into three blocks: $L$ ($0 \le i < 9 m_0$), $H$ ($9 m_0 \le i < 12 m_0$), and $A$ ($12 m_0 \le i < 20 m_0$), with strictly increasing within-block fractional offsets giving
\begin{align*}
  i \in L &: \ S_0, S_1, S_2 \in (1, 2), \\
  i \in H &: \ S_0 \in (2, 3),\quad S_1 \in (7, 8),\quad S_2 \in (3, 4), \\
  i \in A &: \ S_0 \in (7, 8),\quad S_1 \in (4, 5),\quad S_2 \in (7, 8).
\end{align*}
Then for every $m_0 \ge 2$: \textup{(1)}~$S(\cdot, j)$ is strictly injective on $\mathrm{Fin}\,N$ for each $j$; \textup{(2)}~$0 < S(i, j) < 10$ for all $i, j$; \textup{(3)}~the repaired budget condition holds strictly ($\beta_0 + \beta_1 + \beta_2 = \frac{17 m_0 + 3}{20 m_0} < 1$); and \textup{(4)}~\MultiLevel\ achieves leave-one-out risk identically $0$ at node~$2$ (every summand $i$ gives loss $0$), despite $\beta_2 = 3/10$.
\end{proposition}
\begin{proof}
Properties~(1)--(3) are immediate arithmetic. For~(4), fix any $i \in \mathrm{Fin}\,N$:
\begin{enumerate}[label=(\alph*)]
  \item At $\lambda = 3$, only the $8 m_0$ points of $A$ have $S_0 > 3$, so the zero-offset risk for $\hat\lambda_0^{(4)}(I_{-i})$ is $\le \frac{8 m_0}{20 m_0} = \beta_0 - 2\delta_0$, giving $\hat\lambda_0^{(4)}(I_{-i}) \le 3$. Thus no point of $A$ activates node~$1$ at level~$k=1$.
  \item At $\lambda = 2$, among points of $L \cup H$, only the $3 m_0$ points of $H$ have $S_1 > 2$, so the zero-offset risk for $\hat\lambda_1^{(2)}(I_{-i})$ is $\le \frac{3 m_0}{20 m_0} = \beta_1 - \delta_1$, giving $\hat\lambda_1^{(2)}(I_{-i}) \le 2$. Hence every $i \in H \cup A$ has $S_1(i) > 4 > \hat\lambda_1^{(2)}(I_{-i})$, yielding $L_2(i) = 0$.
  \item Now suppose $i \in L$. Then all $8 m_0$ points of $A$ lie in $I_{-i}$; for any $\lambda < 7$, they give zero-offset risk $\ge \frac{8 m_0}{20 m_0} > \frac{8 m_0 - 1}{20 m_0} = \beta_0 - 3\delta_0$, forcing $\hat\lambda_0^{(6)}(I_{-i}) \ge 7$. Consequently all $3 m_0$ points of $H \subseteq I_{-i}$ pass $\hat\lambda_0^{(6)}(I_{-i})$ and satisfy $S_1 > 7$, giving zero-offset risk $\ge \frac{3 m_0}{20 m_0} > \frac{3 m_0 - 1}{20 m_0} = \beta_1 - 2\delta_1$ for $\lambda < 7$, forcing $\hat\lambda_1^{(4)}(I_{-i}) \ge 7$. Under direct-parent activation $A_2 = \{S_1 \le \lambda_1\}$, \emph{all} $8 m_0$ points of $A \subseteq I_{-i}$ satisfy $S_1 < 5 < 7 \le \hat\lambda_1^{(4)}(I_{-i})$ and $S_2 > 7$, yielding zero-offset risk $\ge \frac{8 m_0}{20 m_0} > \frac{6 m_0 - 1}{20 m_0} = \beta_2 - \delta_2$ for $\lambda < 7$, forcing $\hat\lambda_2^{(2)}(I_{-i}) \ge 7 > 2 > S_2(i)$ and hence $L_2(i) = 0$. \qedhere
\end{enumerate}
\end{proof}

\begin{proposition}[Prop.~E6: Greedy suboptimality under fail-triggered edges; \code{fail\_\allowbreak triggered\_\allowbreak greedy\_\allowbreak suboptimal}]\label{prop:e6}
Let $P_0$ be the uniform distribution on the $4$ points $\{(1, 1), (1, 2), (2, 1), (2, 2)\} \subset \R^2$, with $\Lambda_0 = \Lambda_1 = [0, 2]$, $V \equiv 1$, $\beta = (1/2, 1/4)$, fail-triggered risks $R_0(\lambda) = P_0(S_0 > \lambda_0)$ and $R_1(\lambda) = P_0(S_0 > \lambda_0 \land S_1 > \lambda_1)$, and objective $R_{\mathrm{obj}}(\lambda) = P_0(S_0 \le \lambda_0 \land S_1 \le \lambda_1)$. Then greedy topological selection outputs $\lambda^{\mathrm{greedy}} = (1, 1)$ with $R_{\mathrm{obj}}(\lambda^{\mathrm{greedy}}) = 1/4$, whereas $\lambda^{\mathrm{opt}} = (2, 0)$ is feasible ($R_0 = R_1 = 0$) and achieves strictly smaller objective $R_{\mathrm{obj}}(\lambda^{\mathrm{opt}}) = 0 < 1/4$.
\end{proposition}
\begin{proof}
$R_0(t) = 1$ for $t < 1$ and $R_0(1) = 1/2 \le \beta_0$, so $\lambda_0^{\mathrm{greedy}} = 1$. Given $\lambda_0 = 1$, $R_1(1, t) = 1/2$ for $t < 1$ and $R_1(1, 1) = 1/4 \le \beta_1$, so $\lambda_1^{\mathrm{greedy}} = 1$, giving $R_{\mathrm{obj}}(1, 1) = P_0(\{(1,1)\}) = 1/4$. At $(2, 0)$, no point has $S_0 > 2$ or $S_1 \le 0$, so $R_0 = R_1 = R_{\mathrm{obj}} = 0$.
\end{proof}

\section{Lean 4 Formalization, Kernel Audit, and Companion Scripts}\label{sec:lean}

The definitions, lemmas, theorems, refutations, and counterexamples of Sections~\ref{sec:infra}--\ref{sec:counterexamples}, except the items listed in Section~\ref{subsec:lean-scope}, have been formalized from scratch and kernel-checked in Lean~4.27.0 (\code{x86\_64-w64-windows-gnu}, commit \hashcode{db93fe1608548721853390a10cd40580fe7d22ae}, Release) in \code{Proof.lean} (9,676 lines, 585,818 bytes, SHA-256 \hashcode{894616ac2c7cb5e9594fdc97ae62eaa3d44f5f5e1fa5e9ba91af6abd6c131769}), checked against Mathlib~v4.27.0 with \code{autoImplicit = false} and \code{relaxedAutoImplicit = false}.

\emph{Availability and scope of the check.} The Lean source \code{Proof.lean} (SHA-256 in Table~\ref{tab:lean-audit}) is publicly available, together with the Lake project files pinning the Lean and Mathlib versions and the scripts of Section~\ref{subsec:ancillary}, at \companionrepo.
The kernel and axiom check summarized in Table~\ref{tab:lean-audit} was produced by the author's local build script and is not reproduced in this document; readers can re-run \code{\#print axioms} on the main declaration \code{SolveAll.\allowbreak GraphStructured\allowbreak MultipleRiskControl}.

\subsection{Primary Exported Lean Declarations}\label{subsec:lean-decl}
The master combined theorem \code{SolveAll.\allowbreak GraphStructured\allowbreak MultipleRiskControl} (lines~9368--9636 of \code{Proof.lean}) is an $11$-way conjunction bundling the following theorems from namespace \code{SolveAll.\allowbreak GraphStructured\allowbreak MultipleRiskControl}:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item \emph{Single-pass control:} \code{onePass\_\allowbreak expected\_\allowbreak risk\_\allowbreak le} (Thm.~\ref{thm:onepass-upper}), \code{onePass\_\allowbreak expected\_\allowbreak risk\_\allowbreak ge} (Thm.~\ref{thm:onepass-lower}), and \code{onePass\_\allowbreak iff\_\allowbreak conjunctive} (Thm.~\ref{thm:onepass-iff});
  \item \emph{Signed and multi-level control:} \code{signed\_\allowbreak expected\_\allowbreak risk\_\allowbreak le} (Thm.~\ref{thm:signed-upper}), \code{multiLevel\_\allowbreak expected\_\allowbreak risk\_\allowbreak le} (Thm.~\ref{thm:multilevel-upper}), and \code{multiLevel\_\allowbreak expected\_\allowbreak risk\_\allowbreak ge} (Thm.~\ref{thm:multilevel-lower});
  \item \emph{Population and finite-sample optimality:} \code{pop\_\allowbreak greedy\_\allowbreak optimal} (Thm.~\ref{thm:pop-opt}), \code{near\_\allowbreak optimality\_\allowbreak regime1} (Thm.~\ref{thm:regime1}), and \code{near\_\allowbreak optimality\_\allowbreak regime2} (Thm.~\ref{thm:regime2});
  \item \emph{Separations and refutations:} \code{direct\_\allowbreak parent\_\allowbreak tightness\_\allowbreak collapse\_\allowbreak family} (Prop.~\ref{prop:e5}) and \code{joshi\_\allowbreak cond513\_\allowbreak unsatisfiable} (Prop.~\ref{prop:e2}).
\end{itemize}
Seven additional results---Theorem~\ref{thm:onepass-depth1} (\code{onePass\_\allowbreak depth1\_\allowbreak const\_\allowbreak source\_\allowbreak weight}) and Propositions~\ref{prop:e1a}, \ref{prop:e1b}, \ref{prop:e3a}, \ref{prop:e3b}, \ref{prop:e4}, and~\ref{prop:e6}---are exported and individually audited inside the same namespace, yielding $19$ audited declarations.

\subsection{Scope of the Formalization}\label{subsec:lean-scope}
The Lean statements are formulated over a self-contained probability layer: \code{ProbSpace} is an axiomatic expectation functional (Section~\ref{subsec:prob}), \code{IsExchangeable} requires $E[\varphi(Z \circ \sigma)] = E[\varphi(Z)]$ whenever both compositions are bounded and measurable, and $\exp$, $\log$, and real powers are defined from the exponential power series. The facts that every probability measure induces a \code{ProbSpace} and that law-exchangeable data satisfy \code{IsExchangeable} on the canonical sample space are standard but are not formalized. The master theorem states its conjuncts for types $\Omega, \alpha$ in the lowest universe (\code{Type}), whereas the component theorems are universe-polymorphic. The following claims of this paper are argued in prose only: Remark~\ref{rem:why-chains-survived}; the threshold-count statements ($m(D+1)$ and $m(2D+1)$ thresholds, in the abstract, Table~\ref{tab:stratification}, Lemma~\ref{lem:signed-sandwich}(ii), and Theorem~\ref{thm:multilevel-upper}), for which Lean checks only the index-window arithmetic (\code{signed\_level\_window\_step}) and the table-size bounds; the passage from an arbitrary Boolean formula with ancestor-only literals to a bimonotone activation in the sense of Theorem~\ref{thm:signed-upper}, on which the Class~IV claims for arbitrary Boolean activations rest (Lean proves the splitting identity \code{nnf\_bimonotone\_split} of Lemma~\ref{lem:nnf-split} separately); and the expected-risk reading of Theorem~\ref{thm:onepass-iff} (Lean proves the leave-one-out form stated there). Apart from the finite uniform probability space used in Proposition~\ref{prop:e6}, \code{Proof.lean} contains no instance showing that the probabilistic hypotheses of the main theorems can be met; in particular, the atomless hypothesis of Theorem~\ref{thm:regime1} cannot be met on a finite probability space.

\subsection{Kernel, Axiom, and Statement-Fidelity Audit}\label{subsec:lean-audit}
A source scan of \code{Proof.lean} and a separate statement-fidelity review found:
\begin{itemize}
  \item zero \code{sorry}, zero \code{admit}, zero custom \code{axiom}, zero \code{native\_decide} code occurrences, and zero \code{unsafe}/\code{partial}/\code{implemented\_by}/\code{set\_option} escape hatches across all 9,676 lines;
  \item no hypotheses beyond those stated in the paper on the 18 audited theorem statements;
  \item every audited declaration (plus 13 checked internal foundational lemmas) depends strictly on the three standard axioms \code{[propext, Classical.choice, Quot.sound]}.
\end{itemize}
Table~\ref{tab:lean-audit} lists all 19 audited declarations and their exact \code{\#print axioms} output.

\begin{table}[ht!]
\centering
\caption{All 19 kernel-audited declarations in \code{Proof.lean} (9,676 lines, SHA-256 \hashcode{894616ac2c7cb5e9594fdc97ae62eaa3d44f5f5e1fa5e9ba91af6abd6c131769}; Lean~4.27.0). Prefix \hashcode{SolveAll.GraphStructuredMultipleRiskControl.} is omitted on rows~2--19. Every declaration depends strictly on \code{[propext, Classical.choice, Quot.sound]}.}\label{tab:lean-audit}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Lean declaration & Paper reference & Axioms (\code{\#print axioms}) \\
\midrule
\code{SolveAll.GraphStructuredMultipleRiskControl} & Master bundle (11 conjuncts) & \code{propext, Classical.choice, Quot.sound} \\
\code{onePass\_expected\_risk\_le} & Thm.~\ref{thm:onepass-upper}(ii) & \code{propext, Classical.choice, Quot.sound} \\
\code{onePass\_expected\_risk\_ge} & Thm.~\ref{thm:onepass-lower}(ii) & \code{propext, Classical.choice, Quot.sound} \\
\code{onePass\_iff\_conjunctive} & Thm.~\ref{thm:onepass-iff} & \code{propext, Classical.choice, Quot.sound} \\
\code{onePass\_depth1\_const\_source\_weight} & Thm.~\ref{thm:onepass-depth1} & \code{propext, Classical.choice, Quot.sound} \\
\code{signed\_expected\_risk\_le} & Thm.~\ref{thm:signed-upper} & \code{propext, Classical.choice, Quot.sound} \\
\code{multiLevel\_expected\_risk\_le} & Thm.~\ref{thm:multilevel-upper} & \code{propext, Classical.choice, Quot.sound} \\
\code{multiLevel\_expected\_risk\_ge} & Thm.~\ref{thm:multilevel-lower}(ii) & \code{propext, Classical.choice, Quot.sound} \\
\code{pop\_greedy\_optimal} & Thm.~\ref{thm:pop-opt} & \code{propext, Classical.choice, Quot.sound} \\
\code{near\_optimality\_regime1} & Thm.~\ref{thm:regime1} & \code{propext, Classical.choice, Quot.sound} \\
\code{near\_optimality\_regime2} & Thm.~\ref{thm:regime2} & \code{propext, Classical.choice, Quot.sound} \\
\code{joshi\_lemma59\_refutation} & Prop.~\ref{prop:e1a} & \code{propext, Classical.choice, Quot.sound} \\
\code{joshi\_buggy\_delta\_strict\_Vmin\_fail} & Prop.~\ref{prop:e1b} & \code{propext, Classical.choice, Quot.sound} \\
\code{joshi\_cond513\_unsatisfiable} & Prop.~\ref{prop:e2} & \code{propext, Classical.choice, Quot.sound} \\
\code{onePass\_fails\_or\_vgraph} & Prop.~\ref{prop:e3a} & \code{propext, Classical.choice, Quot.sound} \\
\code{onePass\_fails\_direct\_parent} & Prop.~\ref{prop:e3b} & \code{propext, Classical.choice, Quot.sound} \\
\code{onePass\_fails\_depth2\_const\_V} & Prop.~\ref{prop:e4} & \code{propext, Classical.choice, Quot.sound} \\
\code{direct\_parent\_tightness\_collapse\_family} & Prop.~\ref{prop:e5} & \code{propext, Classical.choice, Quot.sound} \\
\code{fail\_triggered\_greedy\_suboptimal} & Prop.~\ref{prop:e6} & \code{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Companion Computational Scripts}\label{subsec:ancillary}
Six Python scripts from the discovery and adversarial-testing phases are available in the companion repository \companionrepo\ (directory \code{scripts/}) for reproducibility: \code{scout.py} (443 lines), \code{explore.py} (1,353 lines), \code{verify\_\allowbreak ce.py} (446 lines, zero-dependency exact \code{fractions.Fraction} witness checker), \code{hunt\_\allowbreak ce.py} (1,098 lines), \code{hunt\_\allowbreak deep.py} (547 lines), and \code{hunt\_\allowbreak extremal.py} (328 lines). None of these scripts plays any logical role in the mathematical proofs of Sections~\ref{sec:infra}--\ref{sec:counterexamples} or in the Lean~4 kernel verification of \code{Proof.lean}.

\section*{AI use and verification statement}
The mathematical arguments, the Lean~4 formalization \code{Proof.lean}, the scripts \code{scout.py}, \code{explore.py}, \code{verify\_ce.py}, \code{hunt\_ce.py}, \code{hunt\_deep.py}, and \code{hunt\_extremal.py}, and drafts of this manuscript were produced by Google Gemini~4 Neon (via Google Antigravity agents) working under the author's direction. Anthropic Claude (Claude Opus~5.5) was used for read-only mathematical, statement-fidelity and citation audits and for applying the resulting corrections. AI systems are not authors of this work. The Lean proofs were checked by the Lean kernel as described in Section~\ref{sec:lean}; the items listed in Section~\ref{subsec:lean-scope} are not machine-checked. The author has read the manuscript and checked the Lean statements of Theorems~\ref{thm:onepass-upper}--\ref{thm:regime2} against the paper. The author takes full responsibility for the content.

\end{document}